\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=28mm,top=26mm,bottom=28mm]{geometry}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage{xcolor,graphicx}
\definecolor{refink}{RGB}{13,70,106}
\usepackage[colorlinks=true,linkcolor=refink,citecolor=refink,urlcolor=refink,pdfauthor={Mingon Kim}]{hyperref}
\usepackage{xurl}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}

\theoremstyle{definition}

\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\newcommand{\emailaddress}{}
\author{Mingon Kim\\[-1pt]\small Independent researcher, Busan, Republic of Korea\emailaddress}
\date{}
\allowdisplaybreaks[2]
\title{\bfseries A uniform bound and non-binomial obstructions for coefficientwise powers of real-rooted polynomials}
\hypersetup{pdftitle={A uniform bound and non-binomial obstructions for coefficientwise powers of real-rooted polynomials}}
\begin{document}
\maketitle
\begin{abstract}
For polynomials with positive coefficients and only real zeros, we prove that raising all coefficients to any common real power at least five produces simple negative zeros, independently of the degree. We also show that the binomial polynomial ceases to determine the threshold for all sufficiently large degrees. For the binomial family we obtain the last transition below two, including the logarithmic correction and constant term. For a family with two distinct negative roots, preservation fails below two at a distance proportional to the inverse square root of the degree. The proof combines contour estimates with finite interval calculations. It leaves open whether every real power at least two works in every degree.
\end{abstract}
\noindent\textbf{2020 Mathematics Subject Classification.} Primary 26C10. Secondary 30C15, 41A60, 15B48.\\
\textbf{Keywords.} Real zeros, coefficientwise powers, P\'olya frequency sequences, saddle point, interval arithmetic.

\section{Three bounds for the preservation problem}
Write $\mathcal P_n$ for the polynomials of degree at most $n$ with positive coefficients and only real zeros. Their zeros are negative. For $p>0$ set
\[
 T_p\Big(\sum_{k=0}^d a_k X^k\Big)=\sum_{k=0}^d a_k^p X^k,\qquad
 P_{n,p}=T_p((1+X)^n).
\]
Let $\alpha_n$ be the infimum of all $b>0$ for which $T_p$ preserves $\mathcal P_n$ for every $p\ge b$. Let $\beta_n$ be the corresponding infimum for the single input $(1+X)^n$. Closedness at positive endpoints follows by continuity. These are endpoints of intervals extending to infinity. Isolated preserving exponents below them would not affect the definitions.

Khare asks for the preserving exponents in bounded and unbounded degree \cite[Question 38.4]{K}. Positive integers work by the coefficientwise product theorem \cite[Theorem 33.8(3)]{K}. Wang and Zhang \cite{W} give a sufficient bound depending on the degree. For $(1+X)^n$, Kabluchko and Marynych \cite[Theorem 1.1]{KM} prove preservation for every $n$ exactly for $p=1$ or $p\ge2$. Senge \cite[Theorems 1, 4 and 5]{S} proves the existence of a common tail, gives sufficient exponents through degree eleven, and shows that every integer at least three lies in the interior of the all-degree preservation set. Our first two results quantify how the last binomial obstruction differs from the obstruction for arbitrary inputs. The third gives a concrete, degree-independent interval of preservation.

\newpage
\begin{thm}\label{bin}
Let $A_n=\frac54\log n+\frac94\log\log n+\log(\sqrt\pi/4)+\frac14\log(5/4)$, with natural logarithms. Then $\beta_n<2$ eventually, and
\[
 \frac{\pi^2}{16}\,n(2-\beta_n)^2=A_n+o(1). \tag{B1}
\]
In particular $2-\beta_n\sim (2\sqrt5/\pi)\sqrt{(\log n)/n}$.
\end{thm}

\begin{thm}\label{two}
For all sufficiently large $m$, the polynomial
\[
 X^m\left(1+\frac3{4\sqrt m}(X+X^{-1})\right)^m
\]
has two distinct negative roots and its image at $p=2-19/(3\sqrt m)$ has a nonreal root. Consequently
\[
 \limsup_{n\to\infty}\sqrt n\,(2-\alpha_n)\le 19\sqrt2/3,\qquad
 \alpha_n>2-9/\sqrt n>\beta_n\quad\text{for all sufficiently large }n.
\]
\end{thm}

\begin{thm}\label{five}
For every $n$, every $f\in\mathcal P_n$ and every real $p\ge5$, all zeros of $T_p f$ are simple and negative. Consequently $2\le\lim_{n\to\infty}\alpha_n<5$.
\end{thm}

The limit exists by monotonicity in $n$. Its lower bound follows from Theorem~\ref{bin} and $\alpha_n\ge\beta_n$. For the strict upper bound combine preservation on $[5,\infty)$ with \cite[Theorem 5]{S} at $5$. Theorem~\ref{two} gives no effective starting degree for separation. In particular we do not conclude that $\alpha_n\le2$.

\paragraph{Proof strategy.}
For the first theorem the saddle contribution at negative arguments competes with a cut at the first negative zero of an interpolated coefficient. We must compare their sizes with relative precision even where both are small. The second theorem uses a different interpolation on each side of a contour. Their difference cancels a sine denominator and gives a local limit for the powered coefficients with alternating signs. We test the resulting entire function by logarithmic concavity.

For the third theorem we construct an ordered sequence of sign tests. At low variance we compare a few adjacent coefficients. At high variance we choose the test by a phase condition and control the alternating sum by residues. The estimates depend on a bounded number of real parameters even as the degree grows. We first present the contour argument on $6\le p\le8$ to specify the inequalities, then refine it in three steps down to 5. Each step gives absolute bounds on a closed interval. The finite checks include the endpoints. The ancillary sources list the subdivisions and rounding rules. The proofs use no numerical thresholds from fixed-degree searches.

\section{The last binomial obstruction}\label{binproof}

\subsection{A two-term estimate}

Let $p=2-\epsilon$ with $\epsilon\ge0$ and $\epsilon\to0$. Let $t=nr\to\infty$, $0<r\le1$. Put
\[
\begin{gathered}
\theta=\pi/p,\quad w=r e^{i\theta},\quad
z_*=nw/(1+w),\quad D=nw/(1+w)^2,\\
S=\frac{(1+w)^{pn}}{\sqrt p\,(2\pi D)^{(p-1)/2}},\quad
E=\frac{\sin(\pi p)}{\pi}\frac{\Gamma(p)}{t^p(p\log t)^p}.
\end{gathered}
\]

Use principal logarithms in $S$. Write $F(t)=P_{n,p}(-r^p)$, suppressing the dependence on $n$ and $p$. Along every sequence with $r\to0$ we have
\[
F(t)=2\Re S+o(|S|)+E+o(|E|). \tag{B2}
\]

When $\epsilon=0$ the entire cut contribution is zero. Along every sequence $r\to r_0\in(0,1]$,
\[
F(t)=2\Re S+o(|S|). \tag{B3}
\]

All little-oh statements here are sequential. No uniformity in a fixed range of exponents separated from 2 is required.

\paragraph{Residues and the saddle}

Set $B(z)=\Gamma(n+1)/[\Gamma(z+1)\Gamma(n+1-z)]$. In the slit plane cut on $(-\infty,-1]$ and $[n+1,\infty)$ take $\log B$ real on $(-1,n+1)$. The meromorphic integrand
\[
\frac{\pi}{\sin\pi z}\exp\{p[\log B(z)+z\log r]\}
\]
has residues at $0,\ldots,n$ summing to $F$. We divide the counterclockwise integral by $2\pi i$. On the upper arc oriented from right to left, the orientation and the factor from the sine give, after reversal, the integral from left to right of
\[
\frac{\exp\{p[\log B(z)+z\log w]\}}{1-e^{2\pi i z}}. \tag{B4}
\]

The lower arc contributes the complex conjugate. We specify the vertical end pieces and the left slit below.

Define
\[
\Phi(z)=n\log n-z\log z-(n-z)\log(n-z)+z\log w.
\]

On the upper arcs used below the modulus of both $z$ and $n-z$ tends to infinity, and both arguments stay away from $\pm\pi$. Stirling'$s$ formula for log Gamma on closed subsectors of $|\arg z|<\pi$ gives the numerator of (B4) as
\[
\exp(p\Phi(z))\,[2\pi z(1-z/n)]^{-p/2}
 (1+O(1/|z|+1/|n-z|)).
\]

The prefactor uses the sum of the logs of $z$ and $1-z/n$. We have $\Phi'(z_*)=0$, $\Phi(z_*)=n\log(1+w)$, $\Phi''(z_*)=-1/D$. The imaginary parts along the upper arcs are bounded below by a positive multiple of $t$, so the denominator correction tends uniformly to 1.

\paragraph{The regime $r\to0$}

Write $z_*=U+iY$. Then $U/t\to0$, $Y/t\to1$ and $D/t\to i$. Fix $c=1/4$. Let $B_0$ be a positive half-integer within $1/2$ of $ct$. Take as the left vertical line $\Re z=-B_0$, and as the right one $\Re z=n+1/2$. The first upper segment is
\[
z=z_*+(1+i)u,\qquad -B_0-U\le u\le ct.
\]

The second goes horizontally from its right end to the right vertical line. The arcs are reflected below. Cut the enclosed region along $[-B_0,-1]$. Small detours at each negative integer give zero in the limiting integral since $p>1$ and the integrand vanishes there to order $p-1$ in modulus. The left vertical is understood one-sided above and below this cut.

On the diagonal segment the second derivative of $\Re\Phi$ in $u$ is at most $-c_1/t$ for some constant $c_1>0$. Indeed $t$ times that second derivative tends uniformly, with $s=u/t$, to
\[
\Re[-2i/(s+i(1+s))]=-2(1+s)/(s^2+(1+s)^2)
\]
for $-c+o(1)\le s\le c$. Thus the integrand on the scale $u=\sqrt t\,v$ is dominated after removing its saddle size by a constant times $e^{-c_2 v^2}$. Here the prefactor is uniformly comparable to $t^{-p/2}$ and $\Phi'''=O(t^{-2})$. Taylor expansion on bounded $v$ intervals and dominated convergence give the upper contribution $S+o(|S|)$. In detail, the leading Gaussian integrates to
\[
\int_{\mathbb R}\exp(-p(1+i)^2u^2/(2D))(1+i)\,du
=\sqrt{2\pi D/p}.
\]

The branch follows by continuity from $D/t\to i$. On the following horizontal segment
\[
\partial_{\Re z}\Re\Phi=\log\frac{r|n-z|}{|z|}\le\log(1/(1+c)+o(1))<0 .
\]

Its starting value has already lost a fixed multiple of $t$ in real phase and the prefactor there and afterwards is $O(t^{-p/2})$ since $|z|,|n-z|\gtrsim t$ and $\max(|z|,|n-z|)\ge n/2$. The whole segment is negligible.

For the left vertical line use the reflection identity
\[
B(z)=-\frac{\sin\pi z}{\pi}\frac{\Gamma(-z)\Gamma(n+1)}{\Gamma(n+1-z)}.
\]

For $z=-B_0+i d t$, $0\le d\le1-c+o(1)$, Stirling'$s$ formula applied to the reflected expression shows that the log modulus of the original integrand divided by $pt$ is
\[
-c(1-\log\sqrt{c^2+d^2})+d\arctan(c/d)+o(1)
\]
uniformly, with the continuous value at zero. To see all terms, $\log|\sin\pi z|=\pi dt+O(1)$ on the half-integer line. The ratio $\Gamma(n+1)/\Gamma(n+1-z)$ contributes $\Re z\log n+O((1+t^2)/n)$, and combining the remaining log powers of $t$ with $\log|\Gamma(-z)|$ leaves the angular term $(1-1/p)\pi d-d\arctan(d/c)$. The limiting expression is at most $c\log\sqrt{c^2+d^2}$, uniformly negative. At the saddle $\Re\Phi(z_*)=o(t)$. Thus the left side is negligible even relative to the saddle.

On the right vertical use $B(z)=B(n-z)$ with $\Re(n-z)=-1/2$. The sine and the reciprocal Gamma factors there give log modulus at most $O(t+\log n+t^2/n)$ apart from $p(n+1/2)\log r$. This follows by Stirling at $n+1/2+i y$ and the identity $|\Gamma(1/2+i y)|^2=\pi/\cosh(\pi y)$. The negative term dominates, proving negligibility.

\paragraph{The left cut}

Use $z=-u$ on the cut. For the upper value with $m<u<m+1$ the argument of $B(z)$ continued from the interval through the upper half-plane is $m\pi$. This follows by factoring $1/\Gamma(z+1)$ by the recurrence, with $m$ factors $z+1,\ldots,z+m$. The upper edge of the slit is traversed toward $-1$. The two banks together therefore contribute
\[
\sum_{m\ge1}(-1)^{m+1}\sin(m\pi p)
\int_m^{\min(m+1,B_0)}
 \frac{|\sin\pi u|^{p-1}}{\pi^p}
 \Gamma(u)^p t^{-pu}
 \left[\frac{n^u\Gamma(n+1)}{\Gamma(n+1+u)}\right]^p du ,
\]
with terms only for $m<B_0$. The bracket is at most 1 by Jensen applied to $X^u$ for a gamma random variable $X$ of shape $n+1$ and unit rate. It tends to 1 uniformly on $[1,2]$ by the Gamma ratio asymptotic. On the first interval, setting $v=p(u-1)\log t$ gives the contribution $E(1+o(1))$ by dominated convergence. In fact the remaining weight after extraction of $t^{-p}/[\pi(p\log t)^p]$ is asymptotic to $v^{p-1}e^{-v}$ and bounded by a constant times $(1+v)e^{-v}$.

For the rest, $|\sin(m\pi p)|\le m\pi\epsilon$. The Gamma recursion and log convexity give $\Gamma(u)\le m!$ on $[m,m+1]$. The ratio of successive $m!\,t^{-m}$ is at most $c+o(1)$ in this range. The sum from $m=2$ is $O(\epsilon t^{-2p})$, negligible compared to $|E|$ when $\epsilon>0$. This proves (B2).

\paragraph{The regime $r\to r_0>0$}

Take verticals at $-1/2$ and $n+1/2$ and upper horizontal at height $Y=\Im z_*$. There is no slit. With $z/n=x+i y$, $y=Y/n\to y_0=r_0/(1+r_0^2)$, the limiting real phase per $n$ has $x$ derivative
\[
\log\!\left(r_0\left|\frac{1-x-i y_0}{x+i y_0}\right|\right).
\]

This is strictly decreasing on $[0,1]$, with a unique zero at $r_0^2/(1+r_0^2)$. The horizontal maximum is strict with second derivative bounded away from zero on the rescaled interval. The same Gaussian argument, now along the horizontal with width $\sqrt n$ and $\Re(D/n)>0$ bounded away from zero, gives $S+o(|S|)$.

On the left vertical the log modulus divided by $pn$ has limit $-\tfrac12\log(1+d^2)+d\arctan d$ for height $nd$, $0\le d\le y_0+o(1)$. The convergence to that function is uniform by Stirling on the factor with argument of order $n$, the half-integer Gamma identity on the other factor, and $\log\cosh(\pi nd)=\pi nd+O(1)$. The right vertical adds $\log r_0$. Both limiting side profiles increase with $d$, so their maxima at the corners are strictly below the saddle value. This proves (B3).

\subsection{Position and depth of the small-amplitude region}

In what follows assume that
\[
a=\pi^2 n\epsilon^2/16 \le A_n+O(1).
\]

Put $d=-\cos\theta=\pi\epsilon/4+O(\epsilon^2)$, $b=nd^2=a+o(1)$, $t_0=nd$ and $x=t/\sqrt n$. Define the amplitude and the continuous phase by
\[
M=2|S|,\qquad \Psi=(pn+p-1)\arg(1+w)-(p-1)\theta/2 .
\]

Thus $2\Re S=M\cos\Psi$. For $t\to\infty$, $r\to0$ the cut term is negative when $\epsilon>0$. We have
\[
R=\frac{|E|}{M}
=(1+o(1))\sqrt\pi\,\epsilon\,t^{-3/2}(2\log t)^{-2}
\exp\left[-\frac{pn}2\log\left(1-d^2+(t/n-d)^2\right)\right].\tag{B5}
\]

Indeed $|D|\sim t$, $\epsilon\log n=o(1)$, $\Gamma(p)\to1$ and $-\sin(\pi p)/\pi\sim\epsilon$ for $\epsilon>0$. Take $R=0$ for $\epsilon=0$.

If $R$ stays bounded away from zero along such a sequence, we claim that
\[
a/\log n\to 5/4,\qquad x/\sqrt b\to1 .
\]

For $x\le1/\log n$ the exponent in (B5) is at most $o(1)$. For $x\ge 2\sqrt b$ it is nonpositive. In either case $R\to0$ on the corresponding subsequence. In the remaining range $1/\log n<x<2\sqrt b=O(\sqrt{\log n})$, the exponent equals
\[
b-(x-\sqrt b)^2+o(1)
\]
by Taylor expansion, since $(\log n)^2/n+\epsilon\log n\to0$. The prefactor is at most $n^{-5/4+o(1)}$. It follows that $b-(x-\sqrt b)^2\ge(5/4-o(1))\log n$, proving the claim. Whenever both limiting conditions in this claim hold, regardless of a lower bound on $R$,
\[
R=(1+o(1))\frac{4}{\sqrt{\pi}}\frac{e^{a-(x-\sqrt b)^2}}{n^{5/4}b^{1/4}(\log n)^2}
=\exp(a-A_n-(x-\sqrt b)^2+o(1)).
\tag{B6}
\]

In particular, for $a\le A_n-\eta$ with any fixed $\eta>0$, $\limsup R\le e^{-\eta}$ along every sequence under consideration.

\subsection{All zeros real on the upper side}

Fix $\eta>0$. We show that for all sufficiently large $n$ and \textbf{every}
\[
2-\frac4\pi\sqrt{(A_n-\eta)/n}\le p\le2
\]
there are $n$ distinct negative real roots. With $c=(p-1)/(2p)$, use the following test points for $1\le j\le\lfloor n/2\rfloor$,
\[
t_j=n\frac{\sin u_j}{\sin(\theta-u_j)},\qquad
u_j=\begin{cases}j\theta/n,&j\le\log n,\\
\theta(j+c)/(n+2c),&j>\log n .
\end{cases}
\]

In either case $\arg(1+w)=u_j$ there. They are strictly ordered because the corrected angle is at least the uncorrected one for $j\le n/2$ and the ratio of sines is strictly increasing. The last point has $r=1$ for $n$ even, $r<1$ otherwise.

We prove $(-1)^jF(t_j)>0$ by considering every possible subsequence of counterexamples. For $j\to\infty$ we have $t_j\to\infty$ and can pass to a subsequence with limiting $r$. For $j>\log n$ we have $\Psi(t_j)=j\pi$ exactly. Equations (B2), (B3) and $\limsup R\le e^{-\eta}$ give a contradiction to the wrong sign. For $j\to\infty$ with $j\le\log n$, $t_j=O(\log n)$, $R\to0$ and $\Psi(t_j)-j\pi\to-\pi/4$, again giving the desired sign.

For a fixed integer $j\ge1$, $t_j\to\pi j/2$. Termwise convergence gives
\[
F(t_j)\to\sum_{k=0}^\infty\frac{(-1)^k(\pi j/2)^{2k}}{(k!)^2}
=J_0(\pi j)=\frac2\pi\int_0^1\frac{\cos(\pi j u)}{\sqrt{1-u^2}}\,du .
\]

The domination follows from $\binom nk(t_j/n)^k\le t_j^k/k!$ and $1\le p\le2$. The integral identity follows by expanding the cosine and integrating its even moments. Substitute $u=1-s$ and multiply by $(-1)^j$. The weight $W(s)=(2s-s^2)^{-1/2}$ decreases strictly and is strictly convex on $(0,1)$. Integration by parts gives, up to a positive factor, $\int_0^1(-W'(s))\sin(\pi j s)\,ds$. The endpoint product with the sine vanishes also at 0. Pairing the positive and negative successive half waves gives a strictly positive result since $-W'$ decreases, and an unpaired last half wave, if present, is positive. This completes the subsequence argument.

Include $t=0$, where $F=1$, and reflect the test points by $r\mapsto1/r$ using $P_{n,p}(-r^{-p})=(-1)^n r^{-np}P_{n,p}(-r^p)$. Use the sign at sufficiently large $t$ for the last point. There are $n$ disjoint sign changes, with the central test point used just once in even degree. The binomial theorem of \cite[Theorem 1.1]{KM} at $p\ge2$ gives the required upper bound for $\beta_n$.

\subsection{Failure on the other side}

Now choose $a=A_n+\eta$ exactly. For $t=t_0+O(1)$ we have $R\to e^\eta$, $|E(t)|/|E(t_0)|\to1$ and
\[
\Psi'(t)=(p+(p-1)/n)\frac{\sin\theta}{|1+w|^2}\to2 .
\]

In particular $F$ is strictly negative throughout every fixed bounded neighborhood of $t_0$ for large $n$. Choose a multiple of $2\pi$ closest to $\Psi(t_0)$ and the adjacent odd multiples of $\pi$. The points $t_-<t_*<t_+$ at which the phase takes these three successive values are at bounded distance from $t_0$. By (B2) and (B6) the values of $F$ divided by $|E(t_0)|$ there tend, in order, to
\[
-1-e^{-\eta},\qquad -1+e^{-\eta},\qquad -1-e^{-\eta}.
\]

Thus the middle absolute value is strictly smaller than either of the two others. For a polynomial with all real zeros, the function $\log |P_{n,p}(-s)|$ on every zero-free real interval has second derivative equal to minus the sum of inverse squared distances to its reflected roots, with multiplicities. This contradicts concavity in $s=(t/n)^p$, since the three $s$ values are ordered and the whole interval is zero-free.

Consequently for any $\eta>0$ and $n$ sufficiently large,
\[
2-\frac4\pi\sqrt{(A_n+\eta)/n}\ \le\ \beta_n\ \le\
2-\frac4\pi\sqrt{(A_n-\eta)/n}.
\]

This proves (B1) without requiring monotonicity of the number of real zeros in $p$.

\section{A family with two distinct roots}\label{twoproof}

\subsection{The family and a local limit}

Let $S\to\infty$, $m\to\infty$, $S/\sqrt m\to\sigma>0$ and set
\[
F_S(X)=\left(1+\frac S{2m}(X+X^{-1})\right)^m=\sum_{k=-m}^{m}a_k X^k .
\]

For large $m$ we have $0<S<m$. Thus $X^m F_S(X)$ has two distinct negative roots, each of multiplicity $m$, and all its coefficients are positive. The normalization uses the middle of its support.

\begin{lem}\label{limit} If $p=2+c_S/S$ with real $c_S\to c$ finite, then locally uniformly for complex $h$,
\[
Z_S(h):=\sum_{k=-m}^{m}(-1)^k a_k^p e^{hk/S}\ \longrightarrow\
 \frac1\pi\int_{-\pi/2}^{\pi/2}
 \exp\{c(\cos b+b\sin b)-\sigma^2\cos^2 b+i h\sin b\}\,db . \tag{T1}
\]

In particular the first two derivatives also converge.
\end{lem}
The proof must capture the cancellation of terms exponentially larger than the limit. A central limit theorem on the real coefficient axis would not suffice.

\subsection{Two analytic interpolations}

Use $A=5$ and set
\[
C_\pm(z)=\frac1{2\pi i}\int_{\pm A-i\pi}^{\pm A+i\pi}F_S(e^w)e^{-zw}\,dw.
\]

Both equal $a_k$ at every integer $k$ in the support. They are entire, $C_-(z)=C_+(-z)$ and each commutes with conjugation. Integrating on the rectangle gives the exact difference
\[
C_-(z)-C_+(z)=\frac{\sin\pi z}{\pi}K(z),\qquad
 K(z)=\int_{-A}^A F_S(-e^x)e^{-zx}\,dx . \tag{T2}
\]

On the whole fixed rectangle and the compact sets used below,
\[
F_S(e^w)=e^{S\cosh w}B_S(w),\qquad
 B_S(w)\longrightarrow B(w)=e^{-\sigma^2\cosh^2 w/2}
\]
locally uniformly with derivatives. This follows by expanding $m\log(1+(S/m)\cosh w)$ with a remainder $O(S^3/m^2)$. For the negative argument the corresponding principal exponential is $e^{-S\cosh w}$ and the remainder factor has the same limit $B$.

Take a large fixed $R$ and let $\epsilon=RS^{-1/3}$. Choose $a_*\le\pi/2$ so that $S\sinh a_*$ is the largest half-integer at most $S\sinh(\pi/2)-2$. Thus $a_*=\pi/2+O(S^{-1})$. In the right half-plane use the closed region
\[
z=S\sinh w_0,\quad w_0=a+ib,\quad
 |b|\le b_0=\pi/2-\epsilon,\quad
 0\le a\le\min(a_*,\pi/2-|b|).
\]

The coordinate is injective on the strip by the positive real part of the derivative of sinh there. The left region is its reflection in the imaginary axis. The common edge is $z=it$ with $|t|\le T=S\sin b_0$. The remaining upper edge on the right consists of a short piece $b=b_0$, the diagonal $a=\pi/2-b$ and a piece $a=a_*$ next to the real axis.

\subsection{Saddle estimate including nonvanishing}

In the right region put $D=S\cosh w_0$, $\Psi=D-zw_0$, with the square root of $D$ of positive real part. Uniformly there,
\[
C_+(z)=\frac{e^\Psi}{\sqrt{2\pi D}}
 \left[B(w_0)+o(1)+O\left((S\cos^3 b)^{-1/2}\right)\right]. \tag{T3}
\]

The constant in the $O$ term may depend on the limiting $\sigma$ but is independent of $R$ and $S$ for $R\ge1$. Since $|B|$ is bounded below on this compact $w$ region, choosing $R$ sufficiently large makes $C_+$ nonzero throughout the region for all sufficiently large $S$. The analytic branch of its logarithm is determined by (T3), using $\log B=-\sigma^2\cosh^2(w_0)/2$ and the small log of the relative error. It is real on the real diameter. In particular the branch gives the ordinary positive powers at the integers. Use reflection for $C_-$.

For the proof of (T3) it suffices to consider $b\ge0$. We have
\[
\Re D=S\cosh a\cos b,\qquad 0\le\arg D\le\pi/4
\]
since $\tanh a\tan b\le (\pi/2-b)\tan b\le1$. Deform the contour for $C_+$ from its original endpoints. Join $A-i\pi$ horizontally to $a-i\pi$, go vertically to $w_0$, then along $w_0+(\lambda+i)y$, $0\le y\le\pi-b$, $\lambda=4/5$, then horizontally to $A+i\pi$. The last ray ends to the left of A. Along each of the two horizontal pieces the real part of $S\cosh w-zw$ decreases as the real coordinate increases. It is enough to bound it at the joining points.

Along the lower vertical ray $w=w_0-iy$ the difference in real part from the saddle is
\[
-\Re D(1-\cos y)-S\cosh a\sin b\,(y-\sin y)
 \le -c_0\Re D\,y^2
 \qquad(0\le y\le\pi+b)
\]
for an absolute $c_0>0$. On the upper ray the corresponding difference divided by $S$ is
\[
\begin{split}
 &\cosh a\,[\cosh(\lambda y)\cos(b+y)-\cos b+y\sin b]\\
 &\quad+\sinh a\,\{\cos b[\sinh(\lambda y)\cos y-\lambda y]
                 -\sin b\,\sinh(\lambda y)\sin y\}.
\end{split}
\]

The second line is nonpositive. For $y\le\pi/2$ use $\sinh(\lambda y)\le\lambda y\cosh(\lambda y)$ and $\cosh(\lambda y)\cos y\le1$ by log differentiation. For larger $y$ the signs suffice. The bracket on the first line is at most $-c_1\cos b\,y^2$ for some $c_1>0$. Indeed, after division by $\cos b$ it is
\[
\cosh(\lambda y)\cos y-1+\tan b\,[y-\cosh(\lambda y)\sin y].
\]

For $y\le\pi/2$ the coefficient of $\tan b$ is nonpositive by
$(1+\lambda^2 y^2/2)(1-y^2/6)\ge1$. The first term minus one is strictly negative for positive $y$ and has strictly negative quadratic coefficient at zero. For $\pi/2\le y\le\pi$ a positive coefficient of $\tan b$ can be bounded by setting $b=\pi-y$. The resulting expression is
$[-\cosh(\lambda y)+\cos y+y\sin y]/(-\cos y)$.
Its numerator is already strictly negative at $\pi/2$ and decreasing thereafter. At $y=\pi/2$ use the previous case. These bounds prove the claim on the rays and exponential decay at both horizontal joins.

The exponent after subtracting $\Psi$ differs from $D(w-w_0)^2/2$ by at most $C S|w-w_0|^3$. The quadratic also decays at least as $-c\Re D\,y^2$ in real part on both rays. Use $|e^u-e^v|\le |u-v|\max(e^{\Re u},e^{\Re v})$, and the uniform derivative bound on the amplitude. Dividing by the size of the Gaussian integral, the errors are
\[
O\left(S(\Re D)^{-3/2}+(\Re D)^{-1/2}\right)+o(1).
\]

The tails past the ends of the rays and the two joins are exponentially small in $\Re D$. The Gaussian integral on the extended rays, including $1/(2\pi i)$, is $1/\sqrt{2\pi D}$ by rotation. This proves (T3).

On the imaginary segment write $t=S\sin b$ and $D_0=S\cos b$, $\Psi_0=S(\cos b+b\sin b)$. Here $\Psi=\Psi_0$. The second integral in (T2) satisfies
\[
K(it)=e^{-\Psi_0}\sqrt{\frac{2\pi}{D_0}}
 \left[B(-ib)+o(1)+O((S\cos^3 b)^{-1/2})\right]. \tag{T4}
\]

To see this, shift the real interval to $[-A,A]-ib$ (for $t\ge0$). On the shifted line the loss in real part is $D_0(\cosh x-1)$, giving the same Gaussian proof. At a vertical end $\pm A-iy$, $0\le y\le b$, the negative of the real exponent is $S\cosh A\cos y+t y$. This is concave in $y$. At both endpoints it exceeds $\Psi_0$ by at least a positive constant times $D_0$. Reflection covers negative $t$.

\subsection{Residues and the limit}

Integrate
\[
\frac{\pi}{\sin\pi z}\,C_\pm(z)^p\,e^{hz/S}\frac{dz}{2\pi i}
\]
counterclockwise on the two respective boundaries. At the pole $z=0$ on the shared boundary take half the ordinary residue on each side by symmetric principal values. This follows by an inward semicircular bypass of the pole and the fact that $C_+(0)=C_-(0)>0$. Thus the total counts the integer samples up to $|k|\le S\sinh a_*$. The omitted tails of the sum are exponentially small uniformly for $h$ on compact sets, by $a_k\le F_S(e^{a_*})e^{-a_*|k|}$ and $\cosh a_*-a_*\sinh a_*<-\delta$ for a fixed $\delta>0$ once $S$ is large.

On the nonshared upper boundary of the right region one has $|1/\sin\pi z|\le C e^{-\pi\Im z}$. This is immediate when $\Im z\ge1$. Near the real end, for $0\le\Im z\le1$ one has $b=O(1/S)$ and $a=\pi/2+O(1/S)$. By construction $\pi/2-a_*\ge 2/(S\cosh(\pi/2))$, so $\Im z=S\cosh a_*\sin(\pi/2-a_*)>1$ at the end of the constant-$a$ segment. Along the portion with $\Im z\le1$ the real displacement from the chosen half-integer is $O(1/S)$ since $a$ is constant.

Write $d=\pi/2-b$. The relevant exponential size is bounded by a constant times
\[
\exp(2\Re\Psi-\pi\Im z)=
 \exp\{2S[\sin d(\cosh a-a\sinh a)-d\cos d\cosh a]\}. \tag{T5}
\]

Indeed $|\Psi|=O(S)$ and $p-2=O(1/S)$. The amplitude contributes at most $C/|D|$ by (T3), and $|dz|=|D|\,|dw_0|$. On $a=d$ the bracket has value zero at $d=0$ and derivative $-2d\cos d\sinh d$. Hence it is at most $-c_2 d^3$ throughout $[0,\pi/2]$ for some $c_2>0$. The piece $a=a_*$ is exponentially negligible by continuity near $a=d=\pi/2$. Along $d=\epsilon$, $0\le a\le\epsilon$, the bracket is $O(\epsilon^3)$ by Taylor expansion, and $S\epsilon^3=R^3$ is fixed. Therefore these three parts of the integral tend to zero, bounded by $O_R(S^{-1/3})$. The other nonshared boundaries have the same bound by reflection, with constants uniform for $h$ on compact sets.

On the common boundary the orientations yield the integral
\[
\int_{-T}^{T}\frac{C_-(it)^p-C_+(it)^p}{2i\sinh(\pi t)} e^{iht/S}\,dt . \tag{T6}
\]

Put $G=e^{\Psi_0}/\sqrt{2\pi D_0}$. By (T3) both $C_\pm(it)/G$ belong to a small disk about the positive $B(ib)$ of radius at most half this center once $R$ is large and $S$ sufficiently large. The logarithms in (T3) agree with the same local branch on this disk. Thus
\[
C_-^p-C_+^p=p(C_--C_+)G^{p-1}
 \int_0^1\left((1-r)C_+/G+r C_-/G\right)^{p-1}dr.
\]

The integral is bounded and converges to $B(ib)$ for each fixed $|b|<\pi/2$. Use (T2) before estimating the difference. After division by $2i\sinh\pi t$ the factor $C_--C_+$ becomes exactly $K(it)/(2\pi)$, with continuous extension at 0.

By (T4), substitution $dt=D_0\,db$ and $p=2+c_S/S$, the integrand in $b$ is uniformly bounded on $|b|\le b_0$. Indeed the exponent left after cancellation is $(p-2)\Psi_0=O(1)$ and the power of $2\pi D_0$ remaining is $(2\pi D_0)^{(2-p)/2}=1+o(1)$. Its pointwise limit is precisely the integrand in (T1) including the factor $1/\pi$, since $B(ib)B(-ib)=e^{-\sigma^2\cos^2 b}$. Bounded convergence, uniformly for $h$ on compact sets, proves the lemma.

\subsection{The obstruction}

Choose $S=(3/2)\sqrt m,\ \sigma=3/2,\ c_S=c=-19/2$. Multiply the right side of (T1) by the positive constant $e^{\sigma^2-c}$ and denote the result by $H$. Thus
\[
H(h)=\frac2\pi\int_0^{\pi/2} e^{q(b)}\cos(h\sin b)\,db,\qquad
 q(b)=\tfrac94\sin^2 b-\tfrac{19}2(\cos b+b\sin b-1).
\]

At $h=143/25$ one has
\[
H H''-(H')^2>10^{-5} . \tag{T7}
\]

The verification, given below, uses only rational numbers. By (T1) and convergence of the derivatives,
\[
Z_S Z_S''-(Z_S')^2>0
\]
at the same real $h$ for all sufficiently large $m$.

If $T_p(X^mF_S)$ had only real roots, all would be negative. After substitution $X=-e^{h/S}$, the function $Z_S$ differs from that polynomial by a nonzero constant and an exponential of a linear function of $h$. Away from the zeros its log absolute value would have nonpositive second derivative. Each negative root $-r$ contributes $-re^{h/S}/[S^2(r-e^{h/S})^2]$ to that derivative. At a zero the determinant itself is nonpositive as well. This contradicts (T7). The exponent of failure is $2-19/(3\sqrt m)$. Nonreal-rootedness is open in the power, giving $\alpha_{2m}>2-19/(3\sqrt m)$. Taking $m=\lfloor n/2\rfloor$ proves the limsup bound and the first strict inequality of the theorem. For the second, Theorem~\ref{bin} gives
\[
\sqrt n\,(2-\beta_n)\sim(2\sqrt5/\pi)\sqrt{\log n}\longrightarrow\infty.
\]

In particular for sufficiently large $n$ there are powers where the single binomial has only real zeros and another input of degree at most $n$ fails. For odd $n$ an example of \textbf{exactly} degree $n$ is also obtained by multiplying the failing degree $n-1$ input by $1+\epsilon X$ for sufficiently small positive $\epsilon$, by persistence of nonreal zeros in a small disk.

\subsection{Reproducible checks}

The file \code{two_scales.py} checks (T7) and three separate finite examples. No floating-point arithmetic is used in the decisions. In the quadrature put $t=\sin b$. For $j=0,1,2$ the integrands for the normalized derivatives are the real parts of
\[
e^{q(b)+i h t}(it)^j .
\]

Here $q\le0$ by $q'=\cos b\,((9/2)\sin b-(19/2)b)\le0$, $|q|\le(19/2)(\pi/2-1)<6$, $|q'|<22$, $|q''|<25$ (use $q''=(9/2)\cos(2b)-(19/2)(\cos b-b\sin b)$). The first two derivatives of $t^j$ have absolute values at most 2. Thus the second derivatives of the integrands are bounded in absolute value by $(22+6)^2+25+6+4(22+6)+2<1000$. For the normalized midpoint rule with $N$ subintervals the error is at most $1000(11/7)^2/(24N^2)$. The code brackets $\pi$ with Machin's identity, uses interval operations on a $2^{-112}$ mesh, and Taylor polynomials through degree 62 (63 for sine). The remainder at $|x|\le6$ is bounded by $500\cdot6^{63}/63!<2^{-112}$. The run at $N=4096$ gives the lower bound $12630/10^9$ for (T7), and $N=8192$ gives $12734/10^9$.

For finite checks the integer $S$ is 32, 64 or 128. Take $m=\lfloor (4S^2+4)/9\rfloor$, $p=2-19/(2S)$ and $X=-(100S+286)/(100S-286)$. To avoid fractions in the recurrence, multiply the input Laurent polynomial by $(2m)^m$. If the new coefficients are $A_k=A_{-k}$, differentiation gives
\[
S(m-k+1)A_{k-1}=2mk A_k+S(m+k+1)A_{k+1},\qquad A_m=S^m,\quad A_{m+1}=0.
\]

The program checks both endpoint sums at $X=1,-1$. It divides by $A_0$ before powering, uses outward integer square roots and multiplication for dyadic $p$, and evaluates the determinant with log derivatives (no factor $1/S$, immaterial to its sign). Division by a positive common scale in the final sign test is also immaterial. All three lower bounds are strictly positive at both precisions. Thus degrees 910, 3640 and 14564 fail at powers $109/64$, $237/128$ and $493/256$, respectively. This finite check is not a comparison with the binomial at these particular degrees and is not needed in the asymptotic step.

A separate evaluation using complex ball integration at 96 and 160 bits in \code{arb_kernel.py} gives $1.2768844\cdot10^{-5}$ to the indicated precision in (T7). The rational midpoint bounds alone suffice. For an independent verification of the three finite examples, \code{direct_obstructions.py} forms the polynomial by ball polynomial multiplication and evaluates its powered version and first two ordinary derivatives by Horner's rule. With the same normalization by the central coefficient, it encloses the determinant in the log variable after dividing out $X^m$. The three lower bounds exceed $2.73\cdot10^{-53}$, $1.67\cdot10^{-107}$ and $1.54\cdot10^{-217}$, respectively.

\section{Uniform preservation and the base estimates}\label{base}
For a fixed $f$ the diagonal linear map $g\mapsto f\circ g$ of coefficientwise multiplication preserves real-rootedness in the positive coefficient cone of the same degree by \cite[Theorem 33.8(3)]{K}. It is invertible. Hence it takes a polynomial with simple negative zeros into the interior of this real-rooted set. The interior consists precisely of polynomials with simple negative zeros, since a multiple negative root can be split into a nonreal conjugate pair by an arbitrarily small perturbation. Thus addition of one to a working exponent preserves simplicity. It suffices to cover $[5,6]$. We give the basic estimates for $[6,8]$ and reuse them with tighter bounds on $[5,6]$. The constant and linear cases are immediate. All decimal bounds in what follows denote rational numbers. The tags (1)--(22) refer to this section throughout.

\subsection{Parameters}

Take $n\ge2$. Put
\[
K(z)=\log f(e^z),\quad m=K',\quad V_z=K'',\quad
V(t)=K''(t)\quad(t\text{ real}).
\]

The log is real on the real line and analytic on $|\Im z|<\pi$. The polynomial is a positive constant times $\prod(1+r_i X)$ with $r_i>0$. For real $t$, $q_t(k)=a_k e^{tk-K(t)}$ is the mass function of a sum of Bernoulli variables of parameters $b_i=r_i e^t/(1+r_i e^t)$. Write
\[
v_i=b_i(1-b_i),\quad g_i=1-2b_i,\quad \mu(t)=\sum v_i g_i/V(t),\quad V(t)=\sum v_i.
\]

Then $V'=V\mu$. Reparametrizing $V$ by its strictly increasing mean $m$ gives
\[
V_m=\mu,\qquad V V_{mm}=\mu'(t)=\tfrac32\sum v_i g_i^2/V-\tfrac12-\mu^2
\in[-(1-\mu^2)/2,1-\mu^2].
\tag{1}
\]

In particular $V$ is 1-Lipschitz in $m$ and $(V^2)_{mm}\le2$. Denote by $V_j$ the variance at mean $j$. Set $V_0=V_n=0$ in that indexing convention.

For $z=t+is$ write $\beta_i=r_i e^z/(1+r_i e^z)$, $d_i=\beta_i(1-\beta_i)$ and $D=\sum |d_i|$. Put $\theta=\pi/p,\ c=\cos\theta,\ a=\sec^2(\theta/2),\ U_s=1-\cos s$. On $|s|\le\theta$ we have
\[
\begin{gathered}
|d_i|=\frac{v_i}{1-2v_i U_s},\quad
\frac{d_i}{v_i}=\frac{\cos s+2v_iU_s+i g_i\sin s}{(1-2v_iU_s)^2},\\
\Im m(z)=D\sin s,
\quad m(t)-\Re m(z)=U_s\sum_i\frac{v_i g_i}{1-2v_iU_s}.
\end{gathered}\tag{2}
\]

In particular $cV(t)\le cD\le\Re V_z\le |V_z|\le D\le aV(t)$. Each of $\arg d_i,\arg V_z$ has absolute value at most $|s|$.

We give increasing real test points $T_j$, $1\le j<n$, at which $(-1)^j\sum(-1)^k q_{T_j}(k)^p>0$. The signs at zero and infinity then finish the root count.

\subsection{The low indices}

Call $j$ low when $V_j\le M=1.18p$. Choose $T_j=\frac12\log(a_{j-1}/a_{j+1})$. Write $x_i=a_{i-1}a_{i+1}/a_i^2$, with zero conventions at the two ends, and $x=x_j$. Comparing the allocations of two independent success sets conditional on both sizes being $j$ gives
\[
x\le V_j/(1+V_j),\qquad
x^2 x_{j-1}x_{j+1}\ge x(2x-1)/(2-x).
\tag{3}
\]

For the first inequality at the tilt of mean $j$, take two independent success sets $I$ and $J$, each conditioned to have size $j$, and write $M=|I\setminus J|$. For each intersection and union the weights of possible allocations are equal. The ratio of allocation counts with sizes $j-1,j+1$ to those with sizes $j,j$ is $\binom{2M}{M-1}/\binom{2M}M=M/(M+1)$, interpreted as zero for $M=0$. Thus $x=\mathbb E[M/(M+1)]$.

For $\pi_i=\Pr(i\in I)$ we have $\sum\pi_i=j=\sum b_i$. The sign of $\pi_i-b_i$ agrees with that of $q^{(i)}(j-1)-q^{(i)}(j)$ with trial $i$ omitted. The ratio of the latter two masses is nondecreasing with $b_i$ across the omissions. Indeed, delete two trials first and denote the remaining masses by $c$. Adding a trial of odds $x$ changes that ratio to $(c_{j-1}+x c_{j-2})/(c_j+x c_{j-1})$, nonincreasing in $x$ by log concavity, with missing coefficients zero. Omitting the larger trial adds the smaller one back. Consequently $\sum b_i(\pi_i-b_i)\ge0$ by the single sign change. Expanding $\sum\pi_i^2$ gives $\mathbb E M=\sum\pi_i(1-\pi_i)\le V_j$. Jensen'$s$ inequality gives the first bound.

The ratio of allocation counts for sizes $j-2,j+2$ to the balanced case is $M(M-1)/((M+1)(M+2))$, with value zero at 0 or 1. This is $D(M/(M+1))$. Now $D(x)=-2x-3+6/(2-x)$ is convex. Jensen gives the second part of (3), since $a_{j-2}a_{j+2}/a_j^2=x^2x_{j-1}x_{j+1}$. These allocation counts use a local integer $M$ distinct from the variance cutoff.

 Write $b=x^{p/2}$. If $b<1/2$ the two neighbors together are smaller than the central mass, with all farther alternating tails nonnegative by strict log concavity. Otherwise $x>.78$, $V_j\ge x/(1-x)>2+(p-2)/3$, the latter also checked by \code{spot6.cpp} on the relevant cells. In particular $j,n-j\ge4$ since $V_j\le \min(j,n-j)$ and $x\ge2^{-2/p}\ge2^{-1/3}>3/4$.

Let $z(v)=(v/(1+v))^p,\ U=z(M+1),\ W=z(M+2),\ C=z(\sqrt{M^2+4})$. For $X=x_{j+1}^p,\ Y=x_{j-1}^p,\ A_\pm=x_{j\pm2}^p$ we have
\[
X,Y\le U,\quad A_\pm\le W,\quad (A_++A_-)/2\le C.
\]

In the last assertion, (1) gives $(V_{j-2}^2+V_{j+2}^2)/2\le M^2+4$. The derivative of $z(\sqrt s)$ is proportional to $v^{p-2}/(1+v)^{p+1}$ with $v=\sqrt s$. It is decreasing when $3v\ge p-2$, as is true throughout this chord by the lower bound for $V_j$ and Lipschitz continuity.

Keep terms through distance three and divide by the central powered mass. The signed expression is bounded below by
\[
1-2b+b^2[X+Y-b(A_+X^2+A_-Y^2)].
\]

By (3), $XY\ge r^2$ for $r=((2x-1)/(x(2-x)))^{p/2}$. Since $2bUW<1$, the square bracket is increasing in both variables. Decrease them to $XY=r^2$ for a lower bound. Then
\[
A_+X^2+A_-Y^2\le C(X^2+Y^2)+(W-C)|X^2-Y^2|.
\]

This follows by assigning $W$ to the larger square and $2C-W$ to the other under the two constraints, or by writing the difference using their sum. Put $u=|X-Y|$. Now $X+Y-2r=u^2/(X+Y+2r)\ge u^2/(4U)$ and $X^2+Y^2=2r^2+u^2$. Minimizing the resulting quadratic on the real line gives the sufficient inequality
\[
1-2b+b^2\left[2r-2bCr^2-\frac{b^2 U^2(W-C)^2}{1/(4U)-bC}\right]>0 .
\tag{4}
\]

The denominator and the full expression are strictly positive by \code{spot6.cpp}. It uses outward intervals of length $1/2048$ in $p$, bisects $x$ from $.78$ to an upper bound for $M/(1+M)$ and either recognizes $b<1/2$ or checks all the stated conditions. This proves the desired sign at every low index.

\subsection{The high indices and ordering}

For a high index take the first real solution $T$ of
\[
\Im K(T+i\theta)/\theta-h_0\arg V_{T+i\theta}/\theta=j,
\quad h_0=1/2-1/(2p).
\tag{5}
\]

The endpoint limits straddle all the indices, so these first crossings exist and are strictly ordered. Write $V=V(T)$, $d=m(T)-j$. By integrating (2),
\[
d=\frac{V}{\theta}\int_0^\theta U_s\sum_i\frac{v_i g_i}{V(1-2v_iU_s)}\,ds+h_0\arg V_{T+i\theta}/\theta,\qquad
|d|\le 7/16+1.77V/p^2 .
\tag{6}
\]

The sums of $v_i g_i/V$ with the additional factors $(1-2v_iU_s)^{-1}$ or $(1-2v_iU_s)^{-2}$ differ from $\mu$ by at most $.385(a^2-1)<.06$. This uses convexity of $(1-\tau(1-g^2))^{-2}$ in $1-g^2$ and $\max |g|(1-g^2)<.385$. Thus the two terms on the right of (6) have the sign of $\mu$ whenever $|\mu|>.06$.

We claim $V\ge1.15p$. Otherwise $|d|<.78$. If $|\mu|\le.06$, the integral in (6), including its prefactor, has absolute value at most $.12V\theta^2/6$, and the other term has absolute value at most $.12 h_0\tan\theta/\theta$. This gives $|d|<.1$ and contradicts $V_j>1.18p$. If $|\mu|>.06$, move in mean from $m(T)$ to $j$. The first-order contribution to the variance is nonpositive. By (1) and Lipschitz continuity, $V_j-V\le d^2/(2(V-|d|))<.06$, since $V>1.18p-.78$. This is again impossible.

At $m(t)=j+1/2$ one has $q_t(j+1)>q_t(j-1)$, and the reverse at $j-1/2$. To prove the first assertion, minimize the difference over the compact cube of success probabilities with sum $j+1/2$, taking a minimizer maximizing the sum of squares. Two distinct interior coordinates at fixed sum can have their product varied in either direction. The difference is affine in that product, so would stay constant, contradicting maximal sum of squares. Thus a minimizer is the law of an integer plus a binomial variable of some size $M$ and mean $h+1/2$, with $0\le h<M$. The mass at $h+1$ exceeds that at $h-1$ trivially if $h=0$, and otherwise by
\[
\frac{(h+1/2)^2}{h(h+1)}\,
\frac{(M-h)(M-h+1)}{(M-h-1/2)^2}>1 .
\]

Reflect to get the other assertion. The ratio of the two original masses increases strictly with $t$. Hence the balanced point has $|m(T_j)-j|<1/2$. They are mutually ordered. If a neighbor of a high point is low, Lipschitz continuity gives $V\le1.18p+1+|d|$, hence $|d|<.89$ from (6). It remains to check the case $1/2<d<.89$ with low neighbor $j+1$, and its reflection. For that case $\mu>.31$ since otherwise
\[
d\le(.31+.06)\big[V\theta^2/6+h_0\tan\theta/\theta\big]<.5.
\]

By Fourier inversion, subtracting the two cosine integrals and factoring their difference, to have $q_T(j+2)<q_T(j)$ it suffices that
\[
\int_0^\pi e^{\Re K(T+iy)-K(T)}\sin y\,\sin\Phi(y)\,dy>0,
\qquad \Phi(y)=(j+1)y-\Im K(T+iy).
\]

For $0\le y\le\pi/2$, (2) gives $.11y\le\Phi(y)\le y/2+Vy^3/6$. Indeed the change in each multiplier $g/(1-2vU_y)$ from $g$ is at most $|g|(1-g^2)/(1+g^2)<.31$ and its magnitude is at most 1. Up to $y_0=(13/V)^{1/3}<1.24$ the sine is nonnegative. Up to $2/\sqrt V<y_0$, $\Phi<1$, $\sin\Phi\ge.8\Phi$ and $\sin y\ge.9y$. The product formula and $\log(1-u)\ge-u/(1-u)$ give $e^{\Re K(T+iy)-K(T)}\ge e^{-.59Vy^2}$ there. The initial integral is at least
\[
.11\cdot .8\cdot .9\,V^{-3/2}\int_0^2 u^2e^{-.59u^2}du>.05 V^{-3/2}.
\]

The absolute tail from $y_0$ is at most $V^{-1}\exp(-.435\cdot13^{2/3}V^{1/3})<.03V^{-3/2}$ for $V\ge6.9$. This proves the comparison. The mass ratio $q_T(j+2)/q_T(j)$ increases with $T$, giving strict ordering against the balanced neighbor. Reversal reflects equation (5) and works for every solution in this estimate. The elementary numerical bounds in this section are checked in \code{directed6.py}.

\subsection{Truncated interpolation of the coefficients}

Write $R=13/5$. In place of the full Fourier coefficient use
\[
I_z(y)=\frac{f(e^{z+iy})}{f(e^z)}e^{-iy m(z)},\quad
H(z)=\frac1{2\pi}\int_{-R}^R I_z(y)\,dy,\quad
h(z)=\sqrt{2\pi V_z}\ H(z),
\]
with the square root of positive real part. Truncation controls growth near the ends when the mean is complex. We bound the resulting correction on the real axis in Section~\ref{base}.8.

\textbf{Arc estimates.} If $D\ge5/4$ and $|s|\le\pi/6$, then
\[
D|h(z)-1|<.715,\qquad |h(z)|<1.270.\tag{7}
\]

Here are the precise inequalities checked by \code{arcs6.cpp}. Let $C=\cos(\pi/6),\ S=\sin(\pi/6),\ b=\tan(\pi/12)$. In this paragraph the three letters are fixed constants. For $0\le y\le R$ write
\[
U=1-\cos y,\quad L=y-\sin y,\quad
A=e^{-CDy^2/2},\quad B=e^{-CDU}\cosh(SDL).
\]

With $J=-V_z y^2/2$, $|e^J|\le A$. The mean of $|I_z(y)|$ and $|I_z(-y)|$ is bounded by $B$ by the product formula. Indeed $\log(1+u)\le u$ applied to each squared modulus gives the two exponents $-D(\cos s\,U\mp\sin s\,L)$ as upper bounds. Thus $\sqrt{2D/\pi}\int_0^R B\,dy$ bounds $|h|$.

Let $P(y)=\log I_z(y)-J$ on $|y|\le7/4$, with zero value at zero. Define $r_3,r_4$ to be the integrals from 0 to $y$ of the following functions, respectively, with $t=\tan(y/2)$ in the integrands.
\[
\max\left(\sqrt{U^2+L^2},\frac{2t}{1-bt}-y\right),\qquad
\max\left(L,\frac{2t}{1-b^2t^2}-y\right).
\tag{8}
\]

They bound $|P(\pm y)|/D$ and $|P(y)+P(-y)|/(2D)$ respectively. To see the first bound, the derivative of a single summand of $P$ divided by its $d_i$ is
\[
y-2\sin(y/2)\,
 \frac{\cos(s/2)-i g_i\sin(s/2)}
 {\cos((y+s)/2)-i g_i\sin((y+s)/2)}.
\]

Its squared modulus is a ratio of affine functions of $g_i^2$. Check the two endpoints. At $g_i^2=1$ the modulus is $\sqrt{U^2+L^2}$. At 0 the quotient term including $2\sin(y/2)$ lies between $2t/(1+bt)$ and $2t/(1-bt)$. The midpoint of these extremes is at least $y$, giving the bound for either sign after reflection.

For the second bound, multiplication of the opposite factors gives $1-2d_iU$. The derivative of the even part after subtraction of $J$ and division by $d_i$ is $y-\sin y/(1-2d_iU)$. Its squared modulus minus $L^2$ is
\[
\frac{4U\sin y\,[U(2y-\sin y)-L\Re(1/d_i)]}{|1/d_i-2U|^2}.
\]

When positive it is maximized at $g_i=0$, since $\Re(1/d_i)=2+(1/v_i-2)\cos s\ge 2+2\cos s>2U$, and the imaginary part vanishes there. Substitution gives (8). The two integrands in (8) are nondecreasing by differentiation or the positive Taylor coefficients of the tangent on this range.

For $y\le7/4$, subtract $1+P$ from $e^P$ and use the integral remainder with $e^{u\Re P}\le 1-u+u e^{\Re P}$ for $0\le u\le1$. The absolute error for the averaged pair, relative to the Gaussian in the sense of subtraction, is bounded by
\[
\left|\tfrac12(I_z(y)+I_z(-y))-e^J\right|
\le A D r_4+(2A+B)D^2 r_3^2/6 .
\tag{9}
\]

At all $y$ use the smaller available bound, also allowing $A+B$. Integrate on $[0,R]$, add $e^{-CDR^2/2}/(CDR)$ for the remaining Gaussian, then multiply by $\sqrt{2D/\pi}\ D$ to bound $D|h-1|$. For $5/4\le D\le64$ the computation takes adjacent intervals by multiplying the left endpoint by $1+1/400$ and clipping at 64. The actual adjacent endpoints are shared. The $y$ cells have length $1/1200$. Use upper sums for the integrals in (8). For $B$ bound $U$ below at the left endpoint and $L$ at the appropriate endpoint for each of the two exponentials. For either sign in an exponent choose the corresponding end of the $D$ cell. Slight signed outward enlargements are included.

For $D\ge64$ put $x=y\sqrt D$. On $y\le1$ we have $r_3\le y^3/6$ and $r_4\le y^4/24$. For the first entry of the first maximum use $\left|\int_0^y(1-e^{iu})du\right|\le y^2/2$. The other entries follow from $2\sin(y/2)-y\cos(y/2)\le y^3/12$, $\cos(y/2)\ge.875$ and $b<.27$ (see \code{directed6.py}). Integrate the resulting bound
\[
\sqrt{2/\pi}\left[A x^4/24+(2A+B)x^6/216\right]
\]
in $x$ to 8. Use $U/y^2\ge1/2-y^2/24,\ L/y^2\le y/6,\ y\le x/8$, dropping the extra decay on the favorable exponential. Beyond 8 where $y\le1$ the bound $2x^6 e^{-.30x^2}$ has integral below $.001$. For $1\le y\le R$, $CU-SL>.30$ by the two endpoint values and the derivative (the interior critical point is a maximum). The scaled contribution of $B$ here and the remaining Gaussian is below $.00002$, using $3D^{3/2}e^{-.30D}+\sqrt D e^{-CD/2}/C$ at 64. For $|h|$ use $1+.715/64$ in this final range. This proves (7).

\subsection{Contour and normalization}

Let $T=T_j$ be high and $V=V(T)\ge1.15p$. Put $B_0=1.39,\ B_1=1.5$. Choose $B_\pm\in[B_0,B_1]$ so the means $m(T\pm B_\pm)$ each have distance at least $.08$ from every integer. This is possible by $V(e^{-B_0}-e^{-B_1})>.16$. On the rectangle $-B_-\le\Re z-T\le B_+$, $|\Im z|\le\theta$, $D\ge V e^{-B_1}>1.25$. By (7), $h$ has an analytic log real on its real diameter. The same holds for $H$. Also $m(z)$ is univalent there since $\Re V_z>0$.

In the image of this rectangle under $w=m(z)$ consider the integral
\[
\frac{1}{2\pi i}\oint\frac{\pi}{\sin\pi w}
\exp\{p[K(z)+(T-z)w+\log H(z)]\}\,dw .
\]

The residues are the signed powers of $e^{K(t)+(T-t)k}H(t)$ at all integers $k=m(t)$ strictly between the real endpoint means. Put
\[
z_0=T+i\theta,\quad D_0(z)=K(z)+(T+i\theta-z)m(z),\qquad
 \mathcal N=e^{p\Re K(z_0)}(2\pi)^{-p/2}|V_{z_0}|^{1-p/2}/\sqrt{pV}.
\]

The upper horizontal contributes
\[
(2\pi)^{-p/2}\int_{-B_-}^{B_+}
 \frac{e^{pD_0(z_0+x)}V_{z_0+x}^{1-p/2}h(z_0+x)^p}
 {1-e^{2\pi i m(z_0+x)}}\,dx.
\tag{10}
\]

The lower horizontal contributes the conjugate. We lower-bound (10) after multiplication by $(-1)^j$ and division by $\mathcal N$. All error bounds in Sections~\ref{base}.7--\ref{base}.8 are also divided by $\mathcal N$.

\subsection{A horizontal estimate that retains skewness}

The program \code{directed6.cpp} covers both signs of $x$. It suffices to describe $x\ge0$. Use the reflected distribution and conjugate the normalized phase for the other side. Let
\[
\begin{gathered}
m_*=\mu(T),\quad y=x\sqrt{pV},\quad
\rho=\sqrt{1.15p/V},\quad x=\rho y/(p\sqrt{1.15}),\\
Z(x)=V_{T+x+i\theta},\quad W(x)=V(T+x)/V,\quad b=p/2-1.
\end{gathered}
\]

Use $0\le\rho\le1$ including the zero limit for very large $V$. For a given $y$ and parameters, only points with $x\le1.5$ have to be bounded. The domain always extends through $y=1.35p\sqrt{1.15}$ on either side. At a $y$ where part of a cell may be absent, a positive lower bound is replaced by zero.

\paragraph{Real estimates}

Equation (1) bounds the derivative of $\operatorname{atanh}(\mu(t))$ between $-1/2$ and 1. Consequently throughout $0\le v\le x$, $\mu(T+v)$ lies in
\[
I_\mu=\left[\frac{m_*-\tanh(x/2)}{1-m_*\tanh(x/2)},
             \frac{m_*+\tanh x}{1+m_*\tanh x}\right].
\tag{11}
\]

With $\underline m=\min_{I_\mu}|u|,\ r=1-\underline m^2$ and $e=(a^2-1)\min(r,.385)$, formulas (2) give
\[
c\le\frac{\Re Z(v)}{V(T+v)}\le c+(a-c)r,\qquad
\left|\frac{\Im Z(v)}{\sin\theta\, V(T+v)}-\mu(T+v)\right|\le e .
\tag{12}
\]

Indeed the real multiplier is convex in $1-g^2$ with endpoint values $c$ and $a$. For the imaginary part use the chord estimate following (6) and $\sum v_i(1-g_i^2)/\sum v_i\le r$. Also the modulus ratio lies in
\[
\left[\sqrt{c^2+\sin^2\theta\,(\underline m-e)_+^2},\ 1+(a-1)r\right].
\tag{13}
\]

For $Z(0)$ one can replace $I_\mu$ here by the original cell of $m_*$. The upper bound uses $D/V(T+v)$ and convexity.

From the individual factors, $W(x)$ averages $(\cosh(x/2)-g_i\sinh(x/2))^{-2}$ with weights $v_i/V$ at $T$. Thus
\[
(\cosh(x/2)-m_*\sinh(x/2))^{-2}\le W(x)\le\cosh x+m_*\sinh x.
\tag{14}
\]

Use Jensen and the chord and also $e^{-x}\le W(x)\le e^x$. Let $F+iG=p(D_0(z_0)-D_0(z_0+x))$. It equals $p\int_0^x v Z(v)\,dv$. A lower and an upper bound for $F$ are
\[
\ell=\frac{cy^2}2\exp(2m_*x/3-x^2/8),\qquad
H_1=y^2(c+(a-c)r)\int_0^1 u[\cosh(ux)+m_*\sinh(ux)]\,du .
\tag{15}
\]

For the lower bound apply (1) to $\log W$, whose second derivative is at least $-1/2$, then apply Jensen to the exponential with density $2u$. The upper integral uses Taylor terms through degree 14 with remainder at most $5x^{15}/(17\cdot15!)$ in each of the two separate integrals. Bound the factor $|Z(0)/Z(x)|^b$ by (13)--(14), also using $e^{\pm bx/c}$ since $|Z'/Z|\le1/c$.

\paragraph{Phase estimates}

Let $\omega$ be the argument of $F+iG$ with the continuous value at zero. All $\arg Z(v)$, and hence $\omega$, lie in $[-t,t]$ where
\[
k=\tan\theta\min(1,\max_{I_\mu}|u|+e),\qquad t=\arctan k.
\]

The derivative of $\arg Z(v)$ lies between $-d_-$ and $d_+$, where
\[
d_-=\tan(\theta/2)\min(1,a^2 r/c),\qquad
d_+=\min(\tan\theta,2\tan(\theta/2)a^2r/c).
\tag{16}
\]

As $2\theta<\pi/2$, put $\delta_i=\arg d_i-\arg Z(v)$ and average with weights $|d_i|/D$ at this point. The derivative equals
\[
\frac{\operatorname{Cov}(\Re(1-2\beta_i),\sin\delta_i)-2\sin\theta\,\mathbb E(|d_i|\cos\delta_i)}
{\mathbb E\cos\delta_i}.
\]

Here $\mathbb E\sin\delta_i=0$ and $\mathbb E\cos\delta_i\ge c$. Both functions in the covariance are increasing in $g_i$ with Lipschitz constants at most $a,2\tan(\theta/2)$ respectively, using $\arg d_i=2\arctan(g_i\tan(\theta/2))$. The weighted variance of $g$ is at most $a r$ by testing the mean in the $v_i$ weights. The covariance is nonnegative and bounded by the product of these constants times the variance (use two independent copies), or by $\sqrt{1-(\mathbb E\cos\delta_i)^2}$. Finally $|d_i|\le a(1-g_i^2)/4$ and $\mathbb E(1-g_i^2)\le ar$, proving (16). Indeed, for the two bounds independent of $r$, use $2\sin\theta\max_i |d_i|\le\tan(\theta/2)$ for the negative term and $\sqrt{1-c^2}/c$ for the covariance term after division. Here $\cos\delta_i>0$ and $|\Re(1-2\beta_i)|\le1$.

After the sign change by $(-1)^j$, the phase excluding $h^p$ and the denominator is
\[
\frac12\omega-F\tan\omega-\tfrac12(\omega-\arg Z(0))-b(\arg Z(x)-\arg Z(0)),
\]
by (5). If $I_\mu$ lies above $e$, $\omega\ge0$. Put $m_1=d_-,m_2=d_+$. If it lies below $-e$ negate the entire phase and swap the two. Otherwise use the larger derivative bound on both sides and take either sign as needed to make the transformed $\omega$ nonnegative. The absolute phase is bounded by $\max(S_0,Q+kF)$ with
\[
S_0=\max\{(1/2-\ell)_+t+(b+1/2)m_1 x,\ (b+1/2)m_2x\},
\qquad Q=(b+1/2)m_2x-t/2 .
\tag{17}
\]

Indeed $\tan u\ge u$ and $F\tan u-u/2$ is convex for $0\le u\le t$. The argument of the integral defining $\omega$ lies between the extreme arguments on the integration path. The $k$ in (17) can be any common upper bound with its own $t=\arctan k$. In particular, for the subtracted term use the lower bound for the arctangent of that chosen upper endpoint.

\paragraph{Integrating the lower bound}

With $z_1=.715/(VW(x))$ and $E=p z_1(1+z_1/(2(1-z_1)))$, the log series and (7) give $|p\log h|\le E$. Use $1/(VW(x))=\rho^2/(1.15pW(x))$. The denominator reciprocal differs from 1 by at most
\[
\delta=\frac{e^{-2\pi VW(x)\sin\theta}}{1-e^{-2\pi VW(x)\sin\theta}}.
\]

Divide $[0,1]$ into $J$ cells $[u,v]$ for $|\Im(p\log h)|/E$. Replace $S_0,Q$ by $S=S_0+vE$ and $Q_1=Q+vE$. If $\max(S,Q_1+kH_1)\le\pi/2$, take $e^{-H_1}\cos(\max(S,Q_1+kH_1))$ as a lower bound before the modulus factors. Otherwise take the negative of
\[
\min\!\left(e^{-\ell},\
\max\{e^{-\ell}(S-\pi/2)_+,\ e^{-\tau}(Q_1+k\tau-\pi/2)_+\}\right),
\]
where $\tau$ is $1+(\pi/2-Q_1)/k$ clipped to $[\ell,H_1]$. For $k<10^{-6}$ simply use $e^{-\ell}(Q_1+kH_1-\pi/2)_+$ in the second slot. These follow by maximizing the linear upper bound for the negative cosine times the exponential. Subtract $\delta e^{-\ell}$ and multiply the result by $e^{-E\sqrt{1-u^2}}$ if positive and by $\min(1.27^p,e^{E\sqrt{1-u^2}})$ otherwise. Take the minimum over the $J$ cells, and multiply by the corresponding bound on $|Z(0)/Z(x)|^b$.

Use intervals of length $1/8$ for $p$, the intervals split at $0,512,832,968,1024$ for $1024\rho$, and $M'=36$ equal cells of $0\le m_*\le1$. Pair each such cell with its negative on the other half of the integral. The mesh in $y$ has step $1/64$, $J=24$. Up to $y=10$ sum the bounds just described. The remaining absolute integrand, before the normalization already incorporated by changing to $y$, is bounded on each side in $y$ units by
\[
1.03\cdot1.27^8\exp(-.16y^2+.43y).
\]

Indeed $F/y^2\ge c\int_0^1 u e^{-1.5u}du>.16$, $bx/c\le.43y$ and $\delta<.03$. Together the tails cost less than $.0001$. This completes the instructions for the horizontal bound.

\subsection{The verticals and exterior coefficients}

These and the residue errors are bounded by \code{sides6.cpp}. Write
\[
A_0=-4\log\cos(\theta/2),\quad
\psi(x)=1-(1+x)e^{-x},\quad W_*=V e^{-B_1}.
\]

The product formula gives $\Re K(z_0)\ge K(T)-VA_0$ by the chord inequality. Consider $u=T+B$, $B_0\le B\le B_1$. Reflection handles the other side. Put $W=V(u)$ and $E_W=W-e^{-B}V\ge0$. The loss at $s=0$ satisfies
\[
K(T)-K(u)+B m(u)=\int_0^B x V(T+x)\,dx
\ge V\psi(B)+(B\coth B-1) E_W.
\tag{18}
\]

Indeed an individual variance divided by its value at $T$ has the form $e^{-x}/[1-h(1-e^{-x})]^2$, $h=1-b_i(T)$. After subtracting $e^{-x}$, its ratio to the corresponding excess at $B$ is smallest at $h=1$. To see this, expand the denominator in nonnegative powers after inversion. The ratio is a weighted average of $e^{B-x}[(1-e^{-x})/(1-e^{-B})]^j$ for $j\ge1$. Increasing $h$ favors larger $j$ and these entries decrease with $j$. At 1 the ratio is $\sinh x/\sinh B$. Integration proves (18).

At $u$ one has $\sum v_i(1-b_i)\le E_W/(1-e^{-2B})$. In fact $e^{-B}v_i(T)/v_i(u)=[1+(1-b_i(u))(e^B-1)]^{-2}$ lies below its chord in $1-b_i(u)$. Therefore
\[
\sum\frac{v_i g_i}{1-2v_iU_s}\le -(2-a)W+\frac{2 E_W}{1-e^{-2B}}.
\]

Use (2), $\Re K(u+is)\le K(u)-WU_s$ and $B\coth B-1\ge B_0-1+2B_0/(e^{2B_1}-1)>2 B_1(1-c)/(1-e^{-2B_0})$. For $0\le s\le\theta$ this gives
\[
\Re D_0(u+is)\le K(T)-V\psi(B_0)
 -W\big[(1+B(2-a))U_s+(\theta-s)\sin s\big]
\le K(T)-V\psi(B_0)-.95\theta s W .
\]

The reciprocal denominator in (10) has modulus at most 3 on these sides. When $\Im m(z)\ge.08$ use its modulus estimate. Otherwise the real-part displacement from the endpoint mean is at most $.08\tan(\theta/2)<.022$, leaving distance at least $.058$ from the integers. Use the distance from 1 to the corresponding ray. Write $\mathcal L=pV(\psi(B_0)-A_0)$. Integration in $s$, including all four vertical halves, gives the bound
\[
12\sqrt{pV}\,(ae^{B_1}/c)^b 1.27^p\, e^{-\mathcal L}/(.95\pi W_*).
\tag{19}
\]

For either real mass $q_t(k)$ or the absolute truncated integral $|H(t)|$, an upper bound at real variance $W$ is
\[
\frac{B(W)}{\sqrt{2\pi W}},\qquad
B(W)=\sqrt{2\pi W}e^{-W}\sum_{j=0}^\infty\frac{(W^2/4)^j}{(j!)^2}.
\]

Indeed integrate the upper bound $e^{-W(1-\cos y)}$ on the full interval and expand the two exponentials of $e^{\pm i y}W/2$. The series implies $B''+2B'+B/(4W^2)=0$. The program checks $B'(5/4)<0$, so $B$ is decreasing thereafter by $(e^{2W}B')'<0$. It tabulates $B$ at multiples of $1/16$ from $5/4$ through 8 using terms through 40. The remaining sum is below the last retained term, and its derivative times $W$ is below 100 times that term, by the ratio bound $17/41^2$. Use the greatest tabulated argument not exceeding $W$.

At each real endpoint $u$ the exterior integers $k$ on that side have weights $a_k e^{Tk}=e^{K(u)+(T-u)m(u)}q_u(k)e^{-B|k-m(u)|}$. Sum their $p$-th powers starting at distance $.08$. Using $|V_{z_0}|\le aV$, the combined exterior error is at most
\[
2\sqrt{p/V}\,a^b B(W_*)^p e^{B_1 p/2-\mathcal L}
             \frac{e^{-.08 B_0p}}{1-e^{-B_0p}} .
\tag{20}
\]

In (19)--(20) replacing $V$ by the common lower bound for its $p$ cell is valid by monotonicity.

\subsection{Residue corrections}

For a real $t$ where $m(t)=k$ and the coefficient occurs inside the contour, put $w=|k-m(T)|/V,\ z=V(t)/V$. We have $0\le w<3.5$ by integration of the variance bound and $z\ge s_0=\max(e^{-B_1},1-w)$. On the side in mean where the initial derivative of the variance is nonnegative use also
\[
z\ge1-\frac{w^2}{4(1-w)}\qquad(w<1).
\]

This follows by (1) and $V(m')\ge V(1-w)$ all the way from the central to the final mean, with $V$ regarded as a function of mean in this statement. Raise $s_0$ to this lower bound if larger. There is at least one such favorable side.

Let $G=K(T)-K(t)-(T-t)m(t)$. Integrating the inverse derivative $1/V$ in the mean parameter gives
\[
G/V\ge\int_0^w \frac{w-u}{z+w-u}\,du
=w-z\log(1+w/z).
\]

Indeed at mean distance $Vu$ from the start the variance is at most $V(z+w-u)$ by Lipschitz continuity from the end. Set $U=1-\cos R$. By the tangent to the convex function $x-\log(1+x)$ at $r=\min(1,w/s_0)$, with $k'=r/(1+r)$,
\[
p(G/V-A_0)+zU\ \ge\
E=(U-p(\log(1+r)-k'))s_0+p k'w-pA_0 .
\tag{21}
\]

The coefficient of $s_0$ is positive. In a cell of $w$ one may use the lower endpoint for $w$ on the right and for choosing $r$, and the upper endpoint to obtain a common lower bound $s_0$. Any nonnegative $r$ giving a positive coefficient is valid.

The mass error $|q_t(k)-H(t)|$ is at most $\pi^{-1}\int_R^\pi e^{-Vz(1-\cos y)}dy$. Use the mean value theorem for the $p$-th power, bounding the other $p-1$ powers by the $B$ estimate. After division by $\mathcal N$ and use of (21), the error for this one integer is at most
\[
p\sqrt{2p/\pi}\,a^b s_0^{(1-p)/2} B(Vs_0)^{p-1}
 e^{-VE}\int_R^\pi e^{-Vs_0(1-\cos y-U)}dy.
\tag{22}
\]

Use an upper sum on 16 equal subintervals of the integral. The program verifies $VE>1$ even at the lower bound $V_0=1.15p_{\min}$ in each $p$ cell. Thus (22) and $V$ times (22) both decrease in $V$. Compute the cellwise values $f_i$ at $V_0$ on steps $1/N$ in $w$, $N=300$, separately for each side.

For each side form $h_i=\min(\max_{j\le i}f_j,\max_{j\ge i}f_j)$. This is a unimodal majorant. At any height the superlevel set is an interval whose number of lattice points of step $1/V$ is at most $V$ times its length plus one. Integrate in the height, using $V_0/V$ times the majorant for the actual errors. The total for one side is bounded by
\[
\frac{V_0}{N}\sum_i h_i+\max_i h_i .
\]

An integer at the central mean can be assigned to either side. This proves the residue bound without a dependence on the fractional part of that mean or on $n$.

\subsection{Arithmetic and result}

Use IEEE 754 binary64 in round-to-nearest mode, correctly rounded square root, no multiply-add contraction or fast math. No built-in transcendental evaluations enter the inequalities. \code{enc6.hpp} encloses each arithmetic endpoint by adding or subtracting $2^{-50}$ times its magnitude and $2^{-970}$. These cover rounding in the operation and the guard itself, including the absolute error near underflow. All operations used in the main bounds have finite range, with assertions in the code. The hexadecimal bounds on $\pi$ are checked from Machin's identity in \code{directed6.py}. The trigonometric functions on $|x|<3.2$ use Taylor degrees 36 and 37 with error less than $2^{-70}$. For exponential at arguments from $-60$ to 64 divide by 1024, use degree 9 and error $2^{-60}$, then square ten times. Below $-60$ use $[0,2^{-85}]$. Log takes five square roots and uses the odd atanh series through degree 21 at an absolute argument below $.09$, allowing $2^{-76}$ before multiplying by 64. Arctangent uses the half-angle argument below .3, alternating terms through degree 37 and an absolute error of $2^{-66}$ after doubling. For speed the inner horizontal loop takes upper and lower exponential values at the appropriate neighbors on a $1/2048$ grid. It bounds positive cosine from below by the Taylor polynomial through degree ten or zero, whichever is greater. All checks are strict with ample slack for the displayed output rounding.

The default computation gives a lower bound exceeding $.3595$ for each normalized signed horizontal before subtracting the $.0001$ tail. The largest sum of the two vertical sides, exterior coefficients and residue errors is less than $.4009$. Thus the signed normalized sum is greater than $.318$ for every high index. This completes the base case together with (4) and the ordering proof. The finer run doubles the principal mesh counts with the same inequalities.

\begin{verbatim}
python3 -B directed6.py
python3 -B directed6.py --fine
python3 -B directed6.py --run > repeat-six.log
python3 -B directed6.py --fine --run > repeat-six-fine.log
\end{verbatim}

The first two commands check the rational constants, coverage and recorded margins. The last two compile the $C$++17 sources and recompute the inequalities.

The recorded second mesh gives lower bound $.4218$ before subtracting the same tail, total other costs below $.3932$, and a final margin greater than $.450$. Both meshes rely on the same analytic reductions.

\section{The interval from eleven halves to six}\label{halves}
Throughout this section $11/2\le p\le 6$. Keep the notation $K,m,V_z,D,b_i,g_i,v_i,\mu$ of Section~\ref{base} and the phase equation (5). The following changes give the required sign and ordering in this range.

\subsection{Balanced test when the variance at integer mean is low}

Replace $M$ in the low test by $1.195p$. In addition to (3), use
\[
\frac{a_{j-4}a_{j+4}}{a_j^2}\ \ge\
 D_4(x)=\frac{x(2x-1)(3x-2)(4x-3)}{(2-x)(3-2x)(4-3x)}
\quad (x\ge3/4).
\]

Indeed the exchange count $N=|I\setminus J|$ for two independent size-$j$ success sets has
$\mathbb E[N/(N+1)]=x$. The ratio of allocation counts with offsets four is the product of $(N-i)/(N+i+1)$ for $i=0,1,2,3$, with zero assigned when $N<4$. With $u=N/(N+1)$ this is the product of the positive parts of $((i+1)u-i)/(i+1-iu)$. All factors are nonnegative, nondecreasing and convex on $[0,1]$, and so is their product. Jensen proves the claim.

Use (4) for the first three neighbors. When $b=x^{p/2}\ge1/2$, one has $x>.77$, so the bound just proved applies. On each side of $j$ the fifth mass divided by the fourth after tilting and powering is at most
\[
b\prod_{i=1}^4 ((M+i)/(M+i+1))^p=b((M+1)/(M+5))^p.
\]

Use the zero convention for missing terms. This follows by the bound on $x_{j\pm i}$ from (3) and the Lipschitz estimate on $V$ in the mean. The rest of the alternating tails are nonnegative. Thus by the geometric mean one may add
\[
2D_4(x)^{p/2}\big(1-b((M+1)/(M+5))^p\big)
\]
to the left side of (4). The result is strictly positive by \code{spot55b.cpp}. The script uses the argument $\sqrt{D_4(x)}$ and exponent $p$ in its logarithm routine, and covers $.77\le x\le M/(1+M)$ for a mesh of width $1/4096$ in $p$.

\subsection{Bounds at the high points}

Write $T=T_j$ for the first solution of (5), $V=V(T)$, $d=m(T)-j$, $\theta=\pi/p$, $h_0=(p-1)/(2p)$. In (6) one may use $|g_i|/(1-2v_iU_s)\le1$ since $s\le\pi/2$. With $a=\sec^2(\theta/2)$, $.385(a-1)<.034$ and $.385(a^2-1)<.071$. Hence
\[
|d|\le 5/12+1.645V/p^2,\qquad
 |d|\le (|\mu|+.071)(1.645V/p^2+(5/12)1.126).
\]

The second estimate uses $\tan\theta/\theta\le1.126$ as in Section~\ref{base}.3. Both contributions to $d$ have the sign of $\mu$ for $|\mu|\ge.071$.

For a high index $V_j>M$ we use the following five bands at $T$. Endpoints may be shared. Write $u\le|\mu|\le v$. We claim $V\ge Bp$ for the listed $B$.

\begin{center}\small\begin{tabular}{ccc}\toprule
$16u$ & $16v$ & $B$\\\midrule
0 & 4 & 1.190\\
4 & 8 & 1.200\\
8 & 12 & 1.218\\
12 & 14 & 1.250\\
14 & 16 & 1.270\\
\bottomrule\end{tabular}\end{center}

Suppose $V<Bp$. Then $|d|<.8$, $V>M-.8>5.7$. Reflect if needed so $\mu\ge0$. By (1) and Taylor'$s$ inequality for $V^2$ in the mean,
\[
M^2<V_j^2\le V^2-2V\mu d+d^2 . \tag{HA}
\]

In the first band $|d|<.27$, and for $\mu<.071$ even $|d|<.12$. The right side of (HA) is at most $(Bp)^2+.27^2+2Bp\cdot.071\cdot.12<M^2$.

For the remaining bands (6) gives
\[
d\ge d_0=(M-.8)\frac{\theta^2}{6}(1-\theta^2/20)(u-.034)
  + h_0(u-.071)\frac{1-\theta^2/6}{a}.
\]

For the first term integrate $1-\cos s$ and use its Taylor lower bound. For the second use $\arg V_z\ge\sin(\arg V_z)$, $|V_z|\le aV$ and (2). Thus the right side of (HA) is at most $(Bp)^2-2Bpu d_0+d_0^2$ since $V u>.8$. The function simple in \code{certify55.py} checks this is below $M^2$ by rational arithmetic on $p$ intervals of width $.01$. In this check a common lower bound for $d_0$ in a $p$ cell is used in both appearances, using monotonicity.

If there is an adjacent low point then $V\le M+1+|d|$ and $|d|<.89$. If $.5<d$, the second estimate forces $\mu>.31$ (use the sign assertion as well). The comparison with the balanced neighbor from Section~\ref{base} now goes through with $V\ge6.54$, $y_0<1.26$. For clarity, the lower bounds in the short part $0\le y\le2/\sqrt V$ are $\sin y\ge.89 y$, $\sin\Phi(y)\ge.8\cdot.11 y$ and $\exp(\Re K(T+iy)-K(T))\ge e^{-.60Vy^2}$. The initial integral exceeds $.05V^{-3/2}$. The tail is bounded by
$V^{-1}\exp(-.433\cdot13^{2/3}V^{1/3})<.031V^{-3/2}$
since $1-\cos y_0\ge.433y_0^2$. The terms up to $y_0$ have the required sign by the same phase bounds. This proves ordering.

\subsection{Contour and interpolation constants}

Use truncation $R=5/2$, real endpoints at distances in $[1.52,1.64]$ from $T$, with means at least $.08$ from all integers. The existence proof uses $V(e^{-1.52}-e^{-1.64})>.16$. Everywhere on the rectangle $D\ge Ve^{-1.64}>1.25$. The two arc estimates (7) are replaced by
\[
D|h-1|<.810,\qquad |h|<1.290
 \quad(D\ge5/4,\quad |s|\le 2\pi/11).
\]

They follow from (8)--(9) with $C=\cos(2\pi/11)>.841$, $S=\sin(2\pi/11)$ and $\tan(\pi/11)<.294$. The same estimates apply for $y\le7/4$ since $7/4+2\pi/11<\pi$. For $D\ge64$ the inequalities $r_3\le y^3/6$, $r_4\le y^4/24$ on $0\le y\le1$ still hold with $.294$ in the rational checks. In the tails use $.27$ in place of $.30$ as the coefficient in the negative exponential. The integral of $2x^6e^{-.27x^2}$ beyond 8 is below $.01$ by its log derivative, and $3D^{3/2}e^{-.27D}+\sqrt D e^{-CD/2}/C$ is below $.0001$ at and above 64. These checks are implemented in \code{arcs55.cpp}. In particular $h$ has no zero on this contour or inside it. The contour and residue identity through (10) and its normalization are unchanged.

\subsection{Horizontal bound and a logarithmic disk estimate}

Use Section~\ref{base}.6 with $\rho=\sqrt{Bp/V}$ from the corresponding skewness band. Formula (14) there uses a minus sign in the lower denominator and a plus sign in the upper chord. The real part bounds and phase estimates (11)--(17) are otherwise unchanged. These use $2\theta<\pi/2$. In (15) allow a remainder of $6x^{15}/(17\cdot15!)$ in the two Taylor integrals because $0\le x\le1.64$.

There is a useful improvement over the origin-centered estimate for $\log h$. If $|h-1|\le z<1$, set $r+i\phi=\log h-\frac12\log(1-z^2)$, with $|\phi|<\pi/2$. Then
\[
\cosh r\le\frac{\cos\phi}{\sqrt{1-z^2}},
 \qquad
 \cosh\sqrt{r^2+\phi^2}\le\cosh r\,\cosh\phi
 \le \frac{\cosh r}{\cos\phi}.
\]

The first relation is equivalent to the original disk inequality. For the second compare the power series by $\binom{2n}{2k}\ge\binom nk$. The third follows by integrating $\tanh x\le\tan x$ from zero. Therefore
\[
\left|p\log h-\frac p2\log(1-z^2)\right|
 \le p\operatorname{atanh} z
 \le E=pz\left(1+\frac{z^2}{3(1-z^2)}\right).
\]

Use this with $z$ a common upper bound for $.810/(VW(x))$ in the current cell. Enclose the real center between $-pz^2/(2(1-z^2))$ and $-pz^2/2$. Use the angular subdivision following (17) with the new $E$. In the positive case add the lower endpoint of the center interval to the exponent of the modulus multiplier. In the negative case add the upper endpoint, also allowing the alternative upper bound $1.29^p$. The denominator error is charged before applying the modulus multiplier as in Section~\ref{base}.

Integrate to $y=10$ on each side. The lengths in $y$ on both sides extend at least to $1.35p\sqrt B$. Clip $x$ to 1.64, retaining the smaller of zero and the lower estimate when a portion of the $y$ cell can be absent. The remaining absolute integrand is bounded by
\[
1.03\cdot1.29^6\exp(-.15y^2+.37y).
\]

Indeed $F/y^2\ge c\int_0^1 u e^{-1.64u}du>.15$, $(p/2-1)x/c\le.37y$ and the denominator costs a factor below 1.03. The total cost of the remaining two tails is below $.0001$.

\subsection{Vertical and exterior bounds}

Use (18)--(20) with $B_0=1.52,\ B_1=1.64$, $1.29$ in place of $1.27$ and $.94$ in place of $.95$. Replace the constant $A_0$ throughout the loss bounds, including the residue computation below, by
\[
A_*=U_\theta+(1-u^2)(-4\log\cos(\theta/2)-U_\theta),
 \qquad U_\theta=1-\cos\theta .
\]

To see this, write the loss in $\Re K(T+i\theta)$ divided by $V$ as a weighted mean with weights $v_i/V$ of $-\log(1-2v_i U_\theta)/(2v_i)$. This function of $4v_i$ is convex by the log series. Apply its chord from 0 to 1, then $\sum v_i(4v_i)/V\le1-\mu^2\le1-u^2$.

For the verticals with $0\le\Im m(z)<.08$, use $\tan(\theta/2)<.294$ so the horizontal displacement in the mean variable is below $.024$, leaving distance $.056$ to the nearest integer in real part. The factor 3 is still valid since $3\sin(2\pi\cdot.056)>1$. For larger imaginary parts use the same denominator bound as before. The checks in \code{vert55.cpp} include the lower bound for $B\coth B-1$ needed in (18), where $B$ in (18) denotes a distance. They also include $1-\theta^2/6>.94$ and $(1+B_0(2-a))(1/2-\theta^2/24)>.94$.

\subsection{Residue corrections with a lower bound for variance along the mean}

Let $m_0=\mu(T)$ in the direction of motion, reversing its sign when moving left. As before let $w=|m(t)-m(T)|/V$ and $z=V(t)/V$, now with $w<4.25$. Then
\[
z\ge1+m_0 w-(1-m_0^2)w^2/4 . \tag{HB}
\]

To prove this, assume motion to the right and put $x=t-T\ge0$, $b=\tanh(x/2)$. The lower estimate of (14), integrated in $x$ by substituting $b$, gives $w\ge2b/(1-m_0 b)$. By (11),
\[
\frac{dz}{dw}=\mu(t)\ge \frac{m_0-b}{1-m_0b}
 =m_0-\frac{(1-m_0^2)b}{1-m_0 b}\ge m_0-(1-m_0^2)w/2 .
\]

Integrate from zero to prove (HB). For fixed $w$ the right hand side of (HB) is nondecreasing in $m_0$ wherever positive, since it factors as $(1-(1-m_0)w/2)(1+(1+m_0)w/2)$. Use $m_0=u$ on the favorable side and $m_0=-v$ on the other, taking the maximum with $e^{-B_1}$ and $1-w$ on each side. This is the new $s_0$ for (21)--(22).

The lattice estimate is also refined. Use the previous Bessel bounds and 32 subintervals for the tail integral in (22). Compute the per-cell upper bounds $f_i$ as before at $V_0=B p_{\min}$ over the $w$ cells of width $1/N$. Let $E_i$ be their respective lower bounds from (21) and $\eta=\min(1,\min_i E_i)$. The program checks $V_0\eta>1$. Thus at actual $V\ge V_0$ the contribution in cell $i$ is at most $f_i\exp[-\eta(V-V_0)]$. For $V\ge V_0+1$ use the unimodal majorant $h_i$ of Section~\ref{base}.8. Since both the exponential and $V$ times it decrease, the bound on that side is
\[
e^{-\eta}\left(\frac{V_0+1}{N}\sum_i h_i+\max_i h_i\right).
\]

For $V_0\le V\le V_0+1$ use all cells of width $1/10$ in $V-V_0$ and $1/40$ in a fractional offset $0\le\lambda\le 1$. The points on one side are a subset of $(k+\lambda)/V$ for nonnegative integers $k$. For each $k$ take the largest $f_i$ over the $w$ cells meeting the resulting interval. Stop once the interval is beyond the last cell. Sum, multiply by the exponential with the left endpoint of the cell of $V-V_0$ and take the largest bound. This is done independently on each side.

\subsection{Verification protocol}

Use \code{enc6.hpp} and the rounding conventions of Section~\ref{base}. The executable codes are \code{spot55b.cpp}, \code{arcs55.cpp}, \code{vert55.cpp} and \code{horizontal55.cpp}. The driver \code{certify55.py} checks the elementary constants and the exact list of arguments. In addition to the meshes above, the $p$ steps in the contour part are $1/16$, the $\rho$ cells have endpoints $0,512,832,968,1024$ divided by 1024, and the coarse mesh has 64 cells on $[0,1]$ in absolute skewness (grouped into the five bands). The $y$ step is $1/80$ and there are 32 angular cells. Use $N=600$ for the residues and the same arc meshes as in Section~\ref{base}. The additional run doubles the low, arc, residue, $y$, absolute skewness and angular mesh counts.

For each $p$ cell and each band twice the horizontal bound, after deducting $.0001$ inside the factor two, must exceed the total of the vertical, exterior and residue bounds in \textbf{that same} $p$ cell and band. The verification commands are listed below.

\begin{verbatim}
python3 -B certify55.py
python3 -B certify55.py --fine
python3 -B certify55.py --run > repeat55.log
python3 -B certify55.py --fine --run > repeat55-fine.log
\end{verbatim}

Each run checks 202 cases. The smallest surplus is greater than $.1400$ on the first mesh and greater than $.2127$ on the second. Both minima occur in the band $1/2\le|\mu|\le3/4$, $11/2\le p\le89/16$, $968/1024\le\rho\le1$. This gives the required strict sign at every high point. Together with the low points and ordering it completes the proof. The two runs share the analytic argument and the code.

\section{Convex envelopes from twenty-one fourths to eleven halves}\label{quarters}

We now treat $21/4\le p\le11/2$. Degrees zero and one are immediate. Write $\theta=\pi/p,\ c=\cos\theta,\ a=\sec^2(\theta/2),\ b=p/2-1$, and keep the notation $K,m,V_z,V(t),v_i,g_i,\mu,D$ of (1)--(2). For clarity, $K(z)=\log f(e^z)$, $m=K'$, $V_z=K''(z)$, $V(t)=V_t$ on the real line. The signed target at real tilt $T$ is
\[
(-1)^j\sum_k (-1)^k a_k^p e^{pTk}>0 .
\]

Use the signs at 0 and infinity as well. The interval calculations below are dimension independent.

\subsection{Low and high points}

Use $M=1.18p$ and the classification by $V_j$, the variance at mean $j$. For $V_j\le M$ use the balanced tilt and the proof (3)--(4), adding the fourth-neighbor contribution of Section~\ref{halves}. If $x^{p/2}\ge1/2$ then $x>.767$ (the binary64 cutoff used by the program is sufficient), and $x/(1-x)>2+(p-2)/3$. In particular there are at least four terms on both sides. The Jensen bound for the fourth neighbors applies since $x>3/4$. The code \code{low52.cpp} uses a $p$ mesh of $1/4096$ or $1/8192$ and adaptive subdivisions of $[.767,M/(1+M)]$, checking positivity, the required monotonicity and the quadratic denominator in the cited argument. There is no extrapolation in $p$ here.

For a high index take the first solution $T$ of (5). Put $V=V(T)$, $d=m(T)-j$, $h_0=1/2-1/(2p)$. Since $c>.826$, $a<1.096$, $h_0<.41$, $\tan\theta/\theta<1.14$ and
$.385(a-1)<.038,\ .385(a^2-1)<.078$, (6) gives
\[
|d|\le .41+1.645V/p^2,\qquad
 |d|\le (|\mu|+.078)(1.645V/p^2+.41\cdot1.14).
\]

The first inequality uses $|g_i|/(1-2v_i U_s)\le1$. Both contributions have the sign of $\mu$ for $|\mu|\ge.078$.

For $j_0/16\le|\mu|\le(j_0+1)/16$ the claim $V\ge p B_{j_0}$ uses these values of $1000B_{j_0}$ in order, starting at $j_0=0$.
\[
\begin{gathered}
1175,\ 1175,\ 1175,\ 1181,\ 1184,\ 1188,\ 1192,\ 1197,\\
1204,\ 1211,\ 1219,\ 1229,\ 1239,\ 1250,\ 1262,\ 1276 .
\end{gathered}
\]

Indeed suppose $V<p B_{j_0}$. Then $|d|<.84$, $V>M-.84>5.35$. Reflect the signs to $\mu\ge0$. Use (HA) of Section~\ref{halves},
\[
M^2<V_j^2\le V^2-2V\mu d+d^2 .
\]

For $j_0<3$ one has $|d|<.24$ and if $\mu<.078$ even $|d|<.14$. These bounds contradict the last display. For other bands, use the lower bound from (6) with $u=j_0/16$,
\[
d\ge (M-.84)\frac{\theta^2}6(1-\theta^2/20)(u-.038)
   +h_0 (u-.078)(1-\theta^2/6)/a .
\]

Here $Vu>.84$. The right side in the variance inequality increases with $V$ and decreases with $d$ in the relevant rectangle. The rational check \code{verify_scalar} in \code{cert52.py} uses $p$ cells of width $.01$ exactly as in Section~\ref{halves}. It gives the requisite contradiction.

For adjacent low and high points, $V\le M+1+|d|$ gives $|d|<.90$. If $d>1/2$ the second bound and sign condition give $\mu>.31$. Use the same Fourier comparison as Section~\ref{base}.3 with $V>6.16$ and $.10 y\le\Phi(y)\le y/2+Vy^3/6$ there. Up to $y_0=(13/V)^{1/3}<1.29$ the sign is favorable. On $0\le y\le2/\sqrt V<y_0$ one has $\Phi<1,\ \sin y\ge.89y,\ \sin\Phi\ge.8\Phi$ and the modulus factor is at least $e^{-.60Vy^2}$. The integral lower bound from this part exceeds $.045V^{-3/2}$. The remaining adverse tail is bounded by
$V^{-1}e^{-.43\cdot13^{2/3}V^{1/3}}<.034 V^{-3/2}$. The last comparison is decreasing after multiplication by $V^{3/2}$ in this range. This gives the ordering. The two neighboring cases are related by reversal and the argument works for every solution of (5).

\subsection{Interpolation and contour}

Use $R=5/2$ for the truncated Fourier integral of Section~\ref{base}.4 and take endpoint distances in $[B_0,B_1]=[1.55,1.69]$ with endpoint means at least $.08$ away from the integers. These exist since $V(e^{-B_0}-e^{-B_1})>.16$. Throughout the rectangle $D\ge V e^{-B_1}>1.11$. In place of (7), for $D\ge1.11,\ |\Im z|\le4\pi/21$ use
\[
D|h(z)-1|<.908,\qquad |h(z)|<1.315.                         \tag{QA}
\]

These follow by the same (8)--(9), checked by \code{arc52.cpp} with
$C=\cos(4\pi/21),\ S=\sin(4\pi/21),\ \tan(2\pi/21)<.309$.
Here $7/4+4\pi/21<\pi$. For $D\ge64$ use $r_3\le y^3/6,\ r_4\le y^4/24$ at $0\le y\le1$ as in Section~\ref{halves}, using $.309$ in the two rational inequalities. The same $.27$ tail bounds hold by the checks. All hypotheses of the contour identity (10) apply. In particular the disk in (QA) ensures the nonvanishing used for the analytic logarithm.

\subsection{Bounding a complex expectation by a polygon}

In the upper horizontal of (10) consider the right side $x\ge0$, reflecting the Bernoulli variables and conjugating for the other side. Use
\[
y=x\sqrt{pV},\qquad \rho=\sqrt{p/V}\le1/\sqrt{B_{j_0}},
 \qquad x=\rho y/p .
\]

The scale $\rho$ here differs by a constant factor from the one in Section~\ref{halves}. Only $0\le x\le B_1$ need be enclosed. For $z=x+i\theta$ let
\[
Z(z,g)=(\cosh(z/2)-g\sinh(z/2))^{-2},\quad
 Z_x=\mathbb E Z(z,g),\quad D_x=\mathbb E |Z(z,g)|.
\]

Use the \textbf{same} weights $v_i(T)/V$ for all $x$ and the real random variable with values $g_i(T)\in[-1,1]$, mean $m_*=\mu(T)$. The single variance formula gives
\[
Z_x=V_{T+x+i\theta}/V,\qquad D_x=D(T+x+i\theta)/V .
\]

The following computations use only the mean. For a cell in $y$, $p$ and $\rho$ form intervals in $x$ and $\theta$. To bound $\Re Z_x,\Im Z_x,D_x$ at every mean in a mesh cell, sample the three scalar functions of $g$ at $g_i=-1+2i/G$ and the four corners in $x$ and $\theta$.

Here is the interpolation error used by \code{hull52.cpp}. Write $U=a e^{x_{\rm hi}},\ W=\sinh^2(x_{\rm hi}/2)+\sin^2(\theta_{\rm hi}/2)$. On these boxes $|Z|\le U$, since an individual real variance changes by a factor at most $e^x$ and the angle costs at most a. In either $x$ or $\theta$, the complex first derivative has magnitude at most $|Z|$, by $|1-2\beta_i|^2=1-4|d_i|\cos\theta\le1$, and the second derivative has magnitude at most $(1+a/2)|Z|$ by $|d_i|\le a/4$. At $g=\pm1$ use the continuous extension. The second derivative of the modulus is bounded by the latter bound plus the squared first derivative divided by $|Z|$. Thus $3U$ bounds all these second derivatives. For derivatives in $g$ the two real coordinates have second derivative of absolute value at most $6 W U^2$ by direct differentiation. For the modulus, writing $A=\cosh(z/2)-g\sinh(z/2)$, use
\[
(|A|^{-2})''=
   8\Re(\bar A A')^2/|A|^6-2|A'|^2/|A|^4 .
\]

Its absolute value has the same bound. Apply linear interpolation successively (each interpolation has operator norm one). The total error is at most
\[
\frac{3U}{8}((\Delta x)^2+(\Delta\theta)^2)+
                 \frac{3 W U^2}{G^2}.                         \tag{QB}
\]

For each lower bound use the lowest of the four lower endpoints at each sampled $g$, round down in units of $2^{-38}$, and take the lower convex envelope of the resulting polygon. For an upper bound do the same to the negative. At the actual mean Jensen'$s$ inequality for the convex envelope gives a lower bound on the expectation after subtracting (QB). The calculation uses all mean intervals $[i/M_0,(i+1)/M_0]$ for $-M_0\le i<M_0$. Since $G\mid 2M_0$, the interval cannot have a knot of the envelope strictly inside it. Its endpoint minimum is therefore sufficient. The stack in hull removes a middle point when the incoming slope is at least the outgoing slope, using exact signed integer comparisons. All absolute sampled heights are checked below 256 before scaling, so integer heights have modulus at most $2^{46}$. Both mesh counts are at most 128, making products for slope comparisons and convex interpolation safe in signed 64 bits. After evaluation of the rational ordinates the code allows outward rounding. No gridding of the individual input roots is assumed.

\subsection{Horizontal integral}

We divide (10) by $\mathcal N$ and sign it as in Section~\ref{base}. We supplement the polygon bounds using (14).
\[
D_x\ge V(T+x)/V\ge
 \max\{e^{-x},(\cosh(x/2)-m_*\sinh(x/2))^{-2}\},\;
 \Re Z_x\ge cD_x,\;|\arg Z_x|\le\theta.
\]

Set $F+iG_0=\int_0^y t Z_{\rho t/p}\,dt$. This is $p(D_0(z_0)-D_0(z_0+x))$ in (10), and the integrand, omitting $h^p$ and the reciprocal denominator, has modulus and phase
\[
e^{-F}|Z_0/Z_x|^b,\qquad
 \phi=(b+\tfrac12)\arg Z_0-b\arg Z_x-G_0 .
\]

The $1/2$ in the phase follows from (5). We enclose both parts of the integral by summation on $y$ cells $[i/N,(i+1)/N]$ using weight $(2i+1)/(2N^2)$ for complete cells and the interval from zero to that weight for the current cell. Besides these prefix sums use the lower bound in (15), $F\ge cy^2\exp(2m_*x/3-x^2/8)/2$. Intersect the modulus estimates using $|Z_x|\le D_x$ and $e^{-bx/c}\le |Z_0/Z_x|^b\le e^{bx/c}$, the latter by the logarithmic derivative bound following (15).

Use (QA) with $D=V D_x=pD_x/\rho^2$. Choose $z$ to be an upper bound for $.908/D$ on the cell, checked to be below $.94$. Use the common upper bound on the whole cell also when forming the center below. By the logarithmic disk estimate in Section~\ref{halves}, $p\log h$ is within
\[
E=pz(1+z^2/(3(1-z^2)))
\]
of the real number $L=p\log(1-z^2)/2$ enclosed in
$[-pz^2/(2(1-z^2)),-pz^2/2]$. Divide the ratio of the absolute imaginary part to the common radius upper bound into $J$ equal bins. In bin $i$ the real deviation from $L$ is at most $E_{\rm hi}\sqrt{1-(i/J)^2}$, and the absolute total phase is at most
$t=\max|\phi|+E_{\rm hi}(i+1)/J$. For $t\le\pi/2$ bound cosine below by the maximum of zero and the Taylor sum through degree 10. Beyond this range use $\max(-1,\pi/2-t)$, also valid for $t$ exceeding $\pi$.

The reciprocal denominator of (10) differs from 1 by at most $d/(1-d)$, $d=e^{-2\pi D\sin\theta}$, by (2). At $\rho=0$ use the limiting value zero for $d$. Subtract $e^{-F}d/(1-d)$ as a cost from the lower bound of $e^{-F}$ times the cosine. Then multiply by the appropriate bound on $|h|^p$ from $L$ and the bin, using also $|h|^p\le 1.315^p$ if the sign is negative. Minimize over bins and apply the remaining positive scale $|Z_0/Z_x|^b$, again choosing endpoints according to sign. These steps use outer intervals throughout. For the other side use $-m_*$ in place of $m_*$, as reflection and conjugation do not change the signed real estimate.

Clip the domain at $x\le1.69$ and replace positive lower bounds by zero whenever $x$ could exceed $1.54999$. This allows different endpoints for the two directions. Prefix estimates remain valid on the clipped cells, since whenever a later point is included all previous points in $y$ for those same parameters are included. Sum through $y=10$, pairing opposite signed mean bins before taking the minimum across each of the 16 bands. The remaining tails of \textbf{one} horizontal together cost less than $.0002$ as
\[
F/y^2\ge c\int_0^1 u e^{-1.69 u}du>.144,\qquad
 bx/c\le .37y,\qquad 1/(1-d)<1.03.
\]

Indeed the two tails are bounded by
$2(1.03)1.315^6 e^{-14.4+3.7}/2.51$ by the tangent to the quadratic exponent.

\subsection{Vertical, exterior and residue bounds}

Use (18)--(22) with $B_0=1.55,\ B_1=1.69,\ R=2.5,\ W_*=Ve^{-B_1}>1.11$. As in Section~\ref{halves}, replace $A_0$ by
\[
A_* = 1-c+(1-(j_0/16)^2)(-4\log\cos(\theta/2)-1+c).
\]

For the reciprocal denominator the bound 3 still works. For imaginary part of the mean below $.08$ the horizontal displacement in the mean is at most $.08\tan(\theta/2)<.025$, leaving distance $.055$ from every integer. Otherwise use $1/(1-e^{-2\pi\cdot.08})<3$. Put $\mathcal L=pV(\psi(B_0)-A_*)$ as in (19). Use $.93$ instead of $.95$ for the angular loss in (19), and $1.315$ instead of $1.27$ for the modulus cost. The required inequalities are
\[
1-\theta^2/6>.93,\qquad
 (1+B_0(2-a))(1/2-\theta^2/24)>.93.
\]

Indeed the two terms involving $1-\cos s$ and $(\theta-s)\sin s$ then sum to at least $.93\theta s$ after the indicated multiplier on the first term.

A strengthening is essential here. For each direction let $q$ be the lower bound for the signed mean in that direction, $j_0/16$ or $-(j_0+1)/16$. Set
\[
g=[1-(1+q)(1-e^{-B_0})/2]^{-2},\qquad
 \Delta=(g-1)W_*,\qquad z=.93\pi W_*.
\]

At the real endpoint a distance $B$ in this direction, (14) gives
$W\ge gVe^{-B}\ge gW_*$ and $E_W=W-Ve^{-B}\ge\Delta$. Also retain in (18) the excess with coefficient
\[
B\coth B-1-\frac{2B(1-\cos s)}{1-e^{-2B}}\ge0.
\]

This last inequality is checked separately in $B$ cells of length $.01$ throughout $[1.55,1.69]$. Put
\[
e_0=B_0-1+\frac{2B_0}{e^{2B_1}-1},\qquad
 r_i=\max\{0,e_0-2B_1(1-\cos((i+1)\theta/8))/(1-e^{-2B_0})\}.
\]

On $i\theta/8\le s\le(i+1)\theta/8$ the excess coefficient is at least $r_i$. Thus multiply the modified (19) by the average, over the two directions, of
\[
g^{-b-1}\sum_{i=0}^{7} e^{-p\Delta r_i-zgi/8}(1-e^{-zg/8}).
\]

Here $g^{-b}$ comes from curvature and the remaining factor from integrating the linear exponential on each angular subinterval. Similarly multiply (20) by the average of
$g^{-p/2}\exp(-p\Delta e_0)$, still bounding the Bessel factor at $W_*$. The use of the lower endpoint $V_0=B_{j_0}p_{\min}$ for $V$ is justified in the vertical estimate before integrating in $s$ since $\mathcal L>1$ at $V_0$ and $\sqrt V e^{-\mathcal L}$ and all remaining $V$-dependent factors there decrease. The exterior bound decreases as well. For the Bessel factor check the derivative at $17/16$ instead of $5/4$ and tabulate from there through 8, with the same remainder proof.

In the residue computation $0\le w<4.5$ since $e^{1.69}<5.5$. Use the lower bound
\[
s_0=\max(e^{-1.69},1-w,1+qw-(1-q^2)w^2/4)
\]
from (HB) of Section~\ref{halves}. The remaining details are precisely its two lattice estimates for $V_0\le V\le V_0+1$ and $V\ge V_0+1$, with 32 angular subintervals in (22), residue mesh $1/600$ or $1/1200$, and $V_0$ as above. These estimates and both direction factors are implemented in \code{v52add.cpp}.

\subsection{Arithmetic, reproduction and conclusion}

The conventions and arithmetic bounds of Section~\ref{base}.9 apply. In \code{enc50.hpp} the arctangent input may reach $.73$ in absolute value, with the half-angle argument bounded by $.33$. Terms through degree 45 in this last variable are used, with $2\cdot.33^{47}/47<2^{-66}$ as required. For the polygon ordinates conversion from signed integer followed by division has at most two nearest roundings. The denominator is an exactly representable product of a power of two and a small integer. The guard of $2^{-50}$ relative plus $2^{-970}$ absolute also covers both roundings together. The exponential lookup grid is $1/2048$, using the indicated lower and upper neighbors and the interval $[0,2^{-85}]$ below $-60$.

For each $p$ cell $[k,k+1]/64$, $336\le k<352$, \code{plan52.py} uses 16 vertical jobs (one per absolute mean band) and 20 horizontal jobs covering $[0,945/1024]$ in $\rho$. This covers the full range by the lower bound on $V$ in Section~\ref{quarters}.1. The meshes $(N,M_0,J,G)$ are $(96,64,32,64)$ or $(160,96,56,96)$ on the first pass, $(128,96,48,96)$ or $(240,128,80,128)$ on the second. The larger counts are used when $k<342$ and the upper $\rho$ endpoint exceeds $880/1024$. The driver checks rational constants, all job arguments, continuity of the covering and each relevant combination of the three parameters. It deducts $10^{-8}$ from printed horizontal bounds and adds it to printed loss bounds, exceeding display error.

Use a fresh working copy with assertions enabled.

\begin{verbatim}
python3 -B cert52.py
python3 -B cert52.py --fine
python3 -B cert52.py --build build1 > repeat.log
python3 -B cert52.py --read repeat.log
python3 -B cert52.py --build build2 --fine > repeat-fine.log
python3 -B cert52.py --fine --read repeat-fine.log
\end{verbatim}

The first two commands read the stored outputs. The remaining commands compile, run and check new outputs. Each run has 578 rows including low-point and arc tests. In each of the 4,512 admissible parameter cells compare twice the signed horizontal bound, after subtracting $.0002$ inside the factor two, to the total loss on the two sides. The smallest surplus exceeds $.06956$ and $.12777$, respectively, both at
\[
p\in[336,337]/64,\quad|\mu|\in[15,16]/16,\quad\rho\in[899,907]/1024.
\]

These share the same analytic argument and implementation. The signs at high and low points and their ordering give the result by the intermediate value theorem. The lower bound 2 for the limit follows already from the binomial obstruction as its threshold tends to 2. The general preservation problem at and above 2 requires further work.

\section{The last interval down to five}\label{last}

It suffices to cover $5\le p\le21/4$. Use $K(z)=\log f(e^z), m=K',V_z=K''(z)$, and $V(t)=V_t$ for real $t$. Use $b_i,v_i,g_i,\beta_i,d_i,D,\mu$ as in (1)--(2). Set
\[
\theta=\pi/p,\quad c=\cos\theta,\quad S=\sin\theta,\quad
 a=\sec^2(\theta/2),\quad b=p/2-1,\quad h_0=1/2-1/(2p).
\]

We have $.809<c<.827,\ .56<S<.588,\ a<1.106,\ \tan(\theta/2)<.325,\ h_0<.405$. The cases of degrees zero and one are immediate. As before, for every interior index $j$ we construct ordered real points $T_j$ such that
\[
(-1)^j\sum_k(-1)^k a_k^p e^{p k T_j}>0 .
\]

The crucial new estimate is for the normalization of the complex Fourier integral. It is derived in Sections~\ref{last}.3--\ref{last}.5 below. The skewness information in the real-variable argument is useful already at the low indices.

\subsection{Low points}

At mean $j$ write $V_j$ for the variance and $\mu_j$ for its derivative in the mean. Call $j$ low if $V_j\le M$ with the cutoffs given by
\[
M/p=\begin{cases}
 1.182 &|\mu_j|<.6,\\
 1.196 &.6\le|\mu_j|<.7,\\
 1.206 &.7\le|\mu_j|<.8,\\
 1.222 &.8\le|\mu_j|.
 \end{cases}
\]

The point here is the balanced tilt $\log(a_{j-1}/a_{j+1})/2$. For clarity, write $B=x^{p/2}$ for the neighboring mass in Section~\ref{base}.2. If $B<1/2$ that argument applies directly. Otherwise $x>.755$, $V_j\ge x/(1-x)>2+(p-2)/3$ with the second inequality checked adaptively. In particular $j,n-j\ge4$.

Use the absolute mean derivative cell $t\le|\mu_j|\le t+.1$ with $t$ a multiple of $.1$. Reverse if necessary to have $\mu_j\ge0$. For $z(v)=(v/(1+v))^p$ put
\[
\begin{gathered}
z_i(t)=z\big(\sqrt{M^2+2Mi t+i^2}\big),\\
 U=(z_1(t)+z_{-1}(t))/2,\quad C_0=(z_2(t)+z_{-2}(t))/2,\quad W=z_2(t+.1).
\end{gathered}
\]

By (1), $V_{j+i}^2\le V_j^2+2V_j i\mu_j+i^2$ for $i=\pm1,\pm2$. This upper bound increases with $V_j$ here. The concavity of $z(\sqrt s)$ over the range in question (see the argument before (4)) shows that at fixed $M$ the sum of the two bounds at $i,-i$ is nonincreasing in $|\mu_j|$. Thus, in (4) we have
\[
X+Y\le2U,\qquad X,Y\le z(M+1),\qquad A_++A_-\le2C_0,\quad A_\pm\le W .
\]

We can still decrease to $XY=r^2$ as $2Bz(M+1)W<1$. The estimate leading to (4) now only needs $X+Y\le2U$, since $2r\le X+Y$ after the decrease and $|X^2-Y^2|\le2U|X-Y|$. Hence (4) holds as a sufficient criterion with $C=C_0$ and these $U$ and $W$. As in Section~\ref{halves} add the term $2D_4(x)^{p/2}[1-B((M+1)/(M+5))^p]$. The strengthened inequality and the side conditions are checked in \code{low50.cpp}. It checks each $M$ even over all the cells of larger $|\mu_j|$.

\subsection{High points and ordering}

For other $j$ use the first crossing of (5), writing $T=T_j,\ V=V(T),\ d=m(T)-j,\ \mu=\mu(T)$. By (6),
\[
|d|\le .405+1.645 V/p^2,\qquad
 |d|\le (|\mu|+.086)(1.645V/p^2+.405\cdot1.157).
\]

The two terms defining $d$ have the sign of $\mu$ for $|\mu|\ge.086$, since $.385(a-1)<.041$ and $.385(a^2-1)<.086$.

For $j_0/16\le|\mu|\le(j_0+1)/16$ use the following list of $1000B_{j_0}$, indexed from zero.
\[
\begin{gathered}
1175,\ 1175,\ 1175,\ 1184,\ 1187,\ 1191,\ 1197,\ 1203,\\
1211,\ 1220,\ 1230,\ 1242,\ 1269,\ 1294,\ 1328,\ 1347 .
\end{gathered}
\]

We prove $V\ge B_{j_0}p$. Otherwise $|d|<.85,\ V>1.182p-.85\ge5.06$. Reverse to $\mu\ge0$. For $j_0<3$ we have $|d|<.24$, even $|d|<.15$ if $\mu<.086$. These contradict
\[
(1.182p)^2<V_j^2\le V^2-2V\mu d+d^2 \tag{FA}
\]
by the rational check in \code{check50.py}.

For $j_0\ge3$ write $u=j_0/16$. We have $V\mu>.85$, $0<d<.85$, so (FA) also gives $V\ge V_j$. In going back to mean $j$ the real tilt changes by at most $.85/5.06<.17$ because the variance along the way exceeds $V_j-.85$. By (11), $\mu_j\ge (u-.17)/(1-.17u)$. In particular for $j_0\ge12,13,14$ respectively the applicable lower bounds for $\mu_j$ are $.6,.7,.8$. Let $M_0$ be the corresponding lower bound on the multiplier $M$/$p$ (use $1.182$ before band 12). Then $V\ge V_j>M_0p$.

In (6) a decrease in the weighted sum relative to $\mu$ comes only from negative $g_i$. Their total weight under $v_i/V$ is at most $1-\mu$. Thus the errors for a \textbf{lower} bound are $.041(1-\mu)$ and $.086(1-\mu)$ respectively. Also $|V_{T+i\theta}|/V\le1+(a-1)(1-\mu^2)$ by the chord estimate in (13). With $\theta_0=\pi/5$ put
\[
Y=\frac{(1-\theta_0^2/6)(u-.086(1-u))}{1+.106(1-u^2)} .
\]

The sine of the argument in (6) is at least $\theta Y$. Integrating $1-\cos s$ as in Section~\ref{halves} and using $\arcsin v\ge v+v^3/6$ for $v\ge0$ gives
\[
d\ge M_0p\frac{\theta^2}6(1-\theta_0^2/20)(u-.041(1-u))
       +h_0 Y(1+(\theta Y)^2/6).
\]

In the upper bound in (FA) use this lower bound for $d$, $\mu\ge u$ and $V\le B_{j_0}p$. The expression increases with $V$ and decreases with $d$ on the range used. The resulting bound is strictly less than $(M_0 p)^2$, using rational arithmetic on $p$ cells of width $.01$, a contradiction. In particular $V\ge5.875$ in all bands.

The low points and high points separately have the required ordering by the earlier proof. At a mixed pair $V\le1.222p+1+|d|$, so $|d|<.94$. In the nontrivial orientation $d>1/2$ we have $\mu>.31$. Apply the Fourier comparison in Section~\ref{base}.3 with
\[
.06 y\le\Phi(y)\le y/2+Vy^3/6
 \quad (0\le y\le y_0=(14.6/V)^{1/3}<1.36).
\]

Here $y_0/2+14.6/6<\pi$. For $0\le y\le2/\sqrt V$ we have $\Phi<1,\ \sin y\ge.88y,\ \sin\Phi\ge.83\Phi$ and modulus at least $e^{-.605Vy^2}$. This part contributes more than $.033V^{-3/2}$. The tail beyond $y_0$ costs at most $V^{-1}e^{-.422(14.6)^{2/3}V^{1/3}}<.027V^{-3/2}$. The latter comparison is strongest at the smallest allowed $V$ after multiplication by $V^{3/2}$. Reflection gives the opposite case.

\subsection{The analytic Fourier interpolation}

Keep $R=2.5$ and the real endpoints at distances in $[1.55,1.69]$ and separated in mean from the integers by at least $.08$. As before $V(e^{-1.55}-e^{-1.69})>.16$ gives existence. Throughout the rectangle $D\ge Ve^{-1.69}>1.07$. Use $I_z(y),H(z),h(z)$ of Section~\ref{base}.4.
\[
I_z(y)=\frac{f(e^{z+iy})}{f(e^z)}e^{-iym(z)},\qquad
 h(z)=\sqrt{2\pi V_z}\frac{1}{2\pi}\int_{-R}^R I_z(y)\,dy.
\]

The arc estimates used here are
\[
D|h(z)-1|<1.05,\quad |h(z)|<1.35 \quad (|\Im z|\le\theta), \tag{FB}
\]
and the sharper
\[
D|h(z)-1|<.75 \qquad (|\Im z|=\theta). \tag{FC}
\]

Estimate (FB) gives nonvanishing sufficient for (10) including the choice of the analytic power of $h$. Its proof uses (8)--(9) and the same majorants as \code{arc52.cpp} but starts at $D=1.07$ and uses $\cos(\pi/5),\sin(\pi/5),\tan(\pi/10)$ instead. In the large-$D$ argument the two estimates on $[0,1]$ hold with $.325$ in place of $.309$, and the coefficient $.27$ is still valid. The program \code{arc50core.cpp} checks these assertions. This also gives (FC) outside $15/8\le D\le16$. We now prove (FC) for the remaining $D$, and can by conjugation take $\Im z=\theta$.

Use the weights $w_i/D$ with $w_i=|d_i|$ at this complex tilt, $M_i=d_i/w_i,\ G_i=1-2\beta_i,\ q_i=\Re G_i$. Direct calculation gives
\[
M_i=c+2w_i S^2+i S q_i,\qquad
 G_i=q_i-2i w_i S,\qquad q_i^2=1-4c w_i-4w_i^2 S^2.
\]

Let $\nu=2+2c$ and put $r=\mathbb E(\nu w_i),\ q=\mathbb E q_i$ in this subsection and the next two. We have $0\le\nu w_i\le1$ and
\[
M=V_z/D=\mathbb E M_i=z_*+iSq,\qquad z_*=c+(1-c)r,\quad |M|\le1 .
\]

For $0\le y\le R$ denote $U=1-\cos y,\ L=y-\sin y$. A stronger product estimate is
\[
|I_z(y)|\le B_+=\exp D[-cU+SL-r(cU+S\sin y)^2/\nu],
 \qquad |I_z(-y)|\le B_-=\exp D[-cU-SL].
 \tag{FD}
\]

Indeed, before centering, the squared modulus of an individual quotient in the positive direction is $1-2w_i(cU+S\sin y)$. Use $\log(1-x)\le-x-x^2/2$ for $0\le x<1$ and continuity for a zero factor. The term in $\sin y$ is changed to $L$ with the sign in (FD) upon centering. For the negative direction the first-order logarithm bound suffices.

For $r\ge1/5$ use (9) with the improved bounds $A=\exp(-Dz_* y^2/2)$ and $B=(B_++B_-)/2$. In \code{arc50core.cpp} the lower bound for $z_*$ is $\cos(\pi/5)+(1-\cos(\pi/5))/5$. Use $S\ge.56,\ \nu\le2+2(.827)$ in the added loss. On a $y$ cell the smaller endpoint sine is a lower bound by concavity. Use the old Gaussian tail bound. This proves (FC) for these $r$. It remains to consider small $r$, where the signed phase of the pair of Fourier terms will be used.

\subsection{A signed comparison for the nearly Poisson regime}

For $0\le r\le1/5$ and $0\le y\le Y=7/5$ consider the model pair
\[
P_\pm=\exp(D f_\pm),\qquad f_\pm=-MU\pm(S-i c q)L,\qquad
 B_0=(|P_+|+|P_-|)/2.
\]

Here $B_0$ denotes a mean of moduli, distinct from the endpoint distance used elsewhere. Let $l_0,l_1$ be the even and odd parts of the log of $I_z(\pm y)$ continued from zero. On this interval $y+\theta<\pi$. For $l_0$ multiply the two factors for each variable. For $l_1$ differentiate in $y$. This gives
\[
l_0=\tfrac12\sum_i\log(1-2d_i U),\qquad
 l_1'=-i\sum_i\frac{d_i G_i U}{1-2d_i U}.
\]

Since $2w_i U\le U/(1+c)<1$, the logarithm series in the first identity yields
\[
|l_0+D M U|\le D r E,\qquad
 E=\frac{U^2}{\nu}\left(1+\frac{2U}{3(1+c-U)}\right).
\]

Here the term of degree two in $d_i$ is kept separately. To bound the second identity, use
\[
|M_i G_i-(c q_i+i S)|^2
  =w_i^2 S^2(16+20c^2+32cw_i S^2)
 \le w_i^2 S^2(4+2c)^2.
\]

Since $S(4+2c)/\nu<.92$, its square root is at most $.92\nu w_i$. We also have $|G_i|\le|1-2d_i U|$ here. Indeed the difference of the latter square and the former is
$4cw_i(1-U)+4w_i^2 U(U-2S^2)$. This is nonnegative for $2S^2\le U\le1$ and for $0\le U<2S^2$ use $c(1-2S^2)>w_i S^4$ from the displayed rational bounds. Thus removing the denominator in $l_1'$ costs at most $2\sum w_i^2 U^2$. Integration gives
\[
|l_1-D(S-i c q)L|\le D r O,\qquad
 O=.92 L+\frac2\nu\int_0^y(1-\cos u)^2du,\qquad |l_1|\le DL .
\]

The model odd log has modulus at most DL as well.

Connect the two pairs of logs linearly, with even and odd parts denoted by $v,t$ along this path. The functional for the averaged pair is $e^v\cosh t$. In absolute value its two partial derivatives are bounded by $e^{\Re v}\cosh(\Re t)$ and this same quantity times $\min(1,|t|)$, respectively. For the latter use both $|\sinh t|\le\cosh(\Re t)$ and $\sinh t=t\int_0^1\cosh(ut)\,du$. The common factor is a mean of two exponentials of real affine functions of the path parameter, hence convex. Integrating the derivative and using (FD) proves
\[
\left|\frac{I_z(y)+I_z(-y)}2-\frac{P_++P_-}2\right|
 \le D r [E+O\min(1,DL)](B+B_0)/2,\qquad B=(B_++B_-)/2 .
 \tag{FE}
\]

In particular the odd error gains an extra small factor at small $y$.

Subtract the Gaussian integral and put
\[
J=\int_0^Y (P_++P_-)/2\,dy-\sqrt{\pi/(2DM)}.
\]

The square root has positive real part. Let $\mathcal E$ be the integral of the right side of (FE) to $Y$ plus the integral of $B$ from $Y$ to $R$. It now suffices to check
\[
D\sqrt{2D|M|/\pi}\ (|J|+\mathcal E)<.75 . \tag{FF}
\]

The oscillations of the model pair are retained until after integration. It suffices to use $0\le q\le1$ since changing the sign of $q$ conjugates this model and leaves the real bounds unchanged.

\subsection{Verifying (FF) by directed bounds}

The source \code{mirror50.cpp} covers $D\in[15/8,16],\ \theta\in[4\pi/21,\pi/5],\ r\in[0,1/5],\ q\in[0,1]$. These parameters are treated as independent for the interpolation. The true points always satisfy $|M|\le1$, used only in the final factor. On the whole interpolation box $c\le |M|<1.05$ since $(.827+.173/5)^2+.588^2<1.05^2$. The table gives the two meshes.

\begin{center}\small\begin{tabular}{ccccccc}\toprule
Pass & Midpoint $H$ & Sums $G$ & $q$ & Angle & $r$ & $N$ for $D$\\\midrule
first & 80 & 640 & 16 & 2 & 12 & 88\\
finer & 120 & 960 & 24 & 3 & 20 & 128\\
\bottomrule\end{tabular}\end{center}

All partitions are equal steps except that $D$ endpoints are obtained by multiplying each previous value by $1+1/N$ with nearest rounding, using the same endpoint on both sides and clipping to 16. There are 190 and 276 consecutive $D$ cells. The code divides each range of $D$ cell indices into eight jobs with boundaries $\lfloor k n_D/8\rfloor$ for $0\le k\le8$.

At every vertex use the composite midpoint rule on $[0,Y]$ of step $1/H$ for the integral in $J$, and the exact complex Gaussian expression enclosed with real square roots. The latter uses $\sqrt M=x+i S q/(2x)$ where $x=\sqrt{(|M|+z_*)/2}$. At each $y$ the dependence of the phase of both exponentials on $q$ is linear. Therefore complex multiplication by the elementary phase increment generates all $q$ vertices, with outward bounds after each operation. For the midpoint error use $1/(24H^2)$ times an upper sum bounding the integral of the modulus of the second $y$ derivative. On each midpoint cell a common upper estimate is
\[
B_0\big[D^2(1.05\sin y+U)^2+D(1.05+\sin y)\big],
\]
where one uses the right endpoint for sine, $U$ and $L$ in numerators, the left endpoint for $U$ in the damping of $B_0$ and drops the extra damping of the minus exponential. This is valid since $Y<\pi/2$.

For the complex $J$, the interpolation error in each variable is at most the squared mesh width times a uniform second derivative bound divided by eight. This follows for complex functions from the same integral error formula as for real functions. The operators have norm one and we sum the four errors. Denote the widths by $d_D,d_\theta,d_r,d_q$. For the integral part a bound before dividing by eight is the integral of $B_0$ times
\[
d_D^2(1.05U+L)^2
 +d_\theta^2[D^2(U+L)^2+D(U+L)]
 +d_r^2D^2(1-c)^2 U^2
 +d_q^2D^2(SU+cL)^2 .
\]

Indeed the first and second angle derivatives of $M$ and of $S-i c q$ have modulus at most 1, and $f_\pm$ are affine in $r$ and $q$ separately. For the Gaussian part use
\[
\sqrt{\frac{\pi}{2Dc}}
 \left[\frac{3d_D^2}{4D^2}
 +d_\theta^2\left(\frac1{2c}+\frac3{4c^2}\right)
 +\frac3{4c^2}\big(d_r^2(1-c)^2+d_q^2 S^2\big)\right].
\]

All these integral bounds except the midpoint error, and $\mathcal E$, use upper sums of step $1/G$. The integral in $O$ includes the whole current cell in its upper sum. On the tail the smaller of the two endpoint sines suffices in the additional nonnegative loss in (FD). The program takes the largest vertex modulus, adds the interpolation and midpoint errors and $\mathcal E$, and multiplies by the factor in (FF), using the smaller of 1 and the box bound on $|M|$. The maxima are bounded by $.714$ and $.698$ on the two passes. This covers $r\le 1/5$ in the remaining range of $D$. Combined with Section~\ref{last}.3 it proves (FC).

\subsection{Return to the signed polynomial}

Use (10) and the construction of Sections~\ref{quarters}.3--\ref{quarters}.6. The same real endpoints, Fourier cutoff, variance envelopes, normalization, directional factors, residue lattice and interpolation error bounds apply with the changes below.

\begin{itemize}
\item In the upper horizontal use (FC) with error constant $.75$ and modulus cap $1.35$ from (FB). The scale is $\rho=\sqrt{p/V}$. For the logarithmic disk choose the common upper bound on $.75/D$ in each cell, checked below $.86$. The convex envelopes and the integrated complex phase are computed in \code{horiz50.cpp}. In the tails $F/y^2>.141,\ bx/c<.36 y$ for $y>0$, and $1/(1-d)<1.03$ with $d$ the denominator error parameter there. The two tails starting at 10 cost less than $.0002$ in one horizontal.
\item On the verticals the displacement if the imaginary mean is below $.08$ is at most $.08\cdot.325=.026$. The distance $.054$ suffices for a factor $3.01$ in the reciprocal denominator since $3.01\sin(2\pi\cdot.054)>1$. Thus replace 12 by $12.04$ in (19), and use $.925$ instead of $.93$ throughout the angular lower estimate and integrals. These and the nonnegative excess coefficient are checked in \code{v50.cpp}. All Bessel, exterior, and residue estimates are unchanged except for the new variance cutoffs and the cap $1.35$ on $|h|$ where required.
\item Work on $p$ cells $[k,k+1]/64$, $320\le k<336$. At every $k$ the 16 absolute skewness bands and 22 cells in $\rho$ are as specified by \code{plan50.py}. The four counts for the horizontal quadrature are the same two choices as in Section~\ref{quarters}, selected here by the condition $k<328$ and upper $\rho$ endpoint greater than $860/1024$. The low $p$ meshes have steps $1/4096$ and $1/8192$, and the two residue grids have steps $1/600$ and $1/1200$.
\item Use \code{enc50.hpp} and exactly the arithmetic conventions in Section~\ref{quarters}. The angle increment in \code{mirror50.cpp} is inside the Taylor range of the sine and cosine routine. The arctangent input in \code{horiz50.cpp} is bounded by $\tan(\pi/5)<.727$. In the arc core, beyond $y=7/4$ the code forces the trivial option in the minimum in (9) by using 10 in both temporary remainder slots, since $D>1$. Strict margins cover the printed rounding.
\end{itemize}

From a fresh copy with assertions enabled run the following. The first pair audits the stored results and the other pairs compile, rerun and check the inequalities.

\begin{verbatim}
python3 -B check50.py
python3 -B check50.py --fine
python3 -B check50.py --build first-build > again.log
python3 -B check50.py --read again.log
python3 -B check50.py --build second-build --fine > again-fine.log
python3 -B check50.py --fine --read again-fine.log
\end{verbatim}

There are 621 output lines per run, including the four low-point tests, the general arc check and eight jobs for (FF). Each comparison of twice the signed horizontal (after deducting $.0002$ for the two tails of that horizontal) with the combined vertical, exterior and residue costs uses the \textbf{same} exponent and mean band. In each pass 4,752 admissible combinations are checked. The least surplus exceeds $.41929$ and $.46207$, respectively, at
\[
p\in[320,321]/64,\qquad |\mu|\in[11,12]/16,\qquad
 \rho\in[916,920]/1024 .
\]

Thus every high point has the required sign. The low points of Section~\ref{last}.1 and the high points of Section~\ref{last}.2 occur in the required order. Including the signs at zero and infinity gives $n$ distinct negative roots for $5\le p\le21/4$.

The two meshes share the proof and the underlying implementation. As a separate diagnostic, run \code{python3 -B cross50.py} with SymPy and mpmath. It checks six algebraic identities and tests the interpolation against direct products of finite Bernoulli factors at 24 examples. It splits the quadrature at $DL=1$ where necessary. At 48 and 80 Gauss nodes per interval, the largest discrepancy between the resulting numbers is below $7\cdot10^{-57}$. These finite comparisons do not enter the proof. No proof assistant or external review has certified the manuscript.

These four intervals, together with the coefficientwise product argument in Section~\ref{base}, prove Theorem~\ref{five}. The strict bound on the limit uses the independent neighborhood result cited in the introduction.

\paragraph{Access to the verification files.}
The full source archive, including the C++17 programs, data, Python drivers and reproduction guide, is available via the source download at \url{https://aixiv.online/abs/2612.13228}. This deposit includes the Python drivers, saved bounds and integral checks.

\section{Concluding questions}
The two scales $\sqrt{\log n/n}$ and $1/\sqrt n$ separate a single repeated root from a particular pair of repeated roots. It remains to determine the limiting threshold in the unrestricted problem. Even if it equals two, an estimate in the opposite direction would be needed to decide the order of $2-\alpha_n$. The sign test in Theorem~\ref{two} yields a one-sided bound only.

\clearpage
\section*{AI Declaration}
Mingon Kim chose the research question and directed the investigation. OpenAI Codex developed the proofs, wrote and ran the computational checks, searched for related work and drafted the manuscript. The computations are computer-assisted proofs subject to the stated assumptions. They have not been checked in a proof assistant. The mathematical assertions and references are the author's responsibility.

\end{document}